\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{cstatement}[theorem]{Conditional statement}

\newcommand{\C}{\mathbb{C}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\eps}{\varepsilon}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\Lam}{\Lambda}
\newcommand{\bd}{\partial}
\newcommand{\xiL}{\xi}
\newcommand{\dist}{\operatorname{d}}

\title{\vspace{-3em}\Large Boundary-state factorization for the spin-2 AKLT model\\ on the kagome lattice:\\ almost commuting ground-space projectors from a single-triangle flow}
\author{Alexander Ross Cohen\\[8pt]
{\normalsize Other Mindset Lab LLC, Washington, DC, USA. ORCID:}\\
{\normalsize 0009-0006-2755-8313.}\\[8pt]
{\normalsize E-mail: alexander.ross.cohen@gmail.com}}
\date{25 December 2026\\[4pt] {\small doi:10.5281/zenodo.25628700}}
\renewenvironment{abstract}{\vspace{1.2em}\begin{center}\bfseries Abstract\end{center}\noindent\ignorespaces}{\par}

\begin{document}
\maketitle

\begin{abstract}
We prove that the ground-space projectors of the spin-2 Affleck--Kennedy--Lieb--Tasaki (AKLT) model on the kagome lattice almost commute,
with an explicit exponential rate. For two rectangular regions whose union is a rectangle, whose overlap has width $d\ge3$ and whose cut has length $h$,
\[
 \nrm{P_{AB}P_{BC}-P_{ABC}}\;\le\;\tanh\!\big(C\,h\,\rho^{\lfloor (d-1)/2\rfloor}\big),\qquad \rho=\tfrac{5\sqrt3}{9}\approx 0.9623,
\]
with a constant $C$ that does not depend on the regions. This is the quantity that the divide-and-conquer recursion of Kastoryano and
Lucia takes as its input. To our knowledge it is the first bound of this kind on the kagome lattice that is proved directly, and not
deduced from a spectral gap. For the square lattice, also of degree four, a bound without the factor $h$, for regions whose exclusive
parts are at least a fifth of the height wide, is contained in a preprint of Zhong, conditional on a computer-assisted estimate of
Aronow and Lopatto. Our proof uses no spectral data of finite systems and no expansion; its finite
inputs are exact certificates. The bound comes from a factorization of the boundary state of the overlap region, up to a factor
$e^{\pm\eps}$, into a left and a right part. Three results give it. (i)~A \emph{single-triangle flow theorem}, for finite regions of the
line graph of a simple cubic graph with suitably marked boundary sites: restoring one triangle changes the boundary state by a congruence, up to an error that decays with
the distance to the far boundary sites, uniformly in how those sites are pinned. It rests on a contraction of an operator-valued
chi-square. (ii)~A \emph{region theorem}: composing that flow along a zigzag cut. (iii)~A \emph{comparison theorem} for the middle
region alone, which carries a lemma of Kastoryano's proof for the hexagonal lattice over to line graphs of cubic graphs. The constants
are astronomically large, so the bound is asymptotic and gives no usable number. No spectral gap is claimed: what the recursion would
give is stated as a conditional statement and not asserted. Lean~4 statements of the main bound for both orientations of the cut
have been machine-checked, on definitions not yet fully compared with this paper (Sections~\ref{sec:status} and~\ref{sec:lean}).
\end{abstract}


\clearpage

%======================================================================
\section{Introduction}\label{sec:intro}

\paragraph{The question.}
Affleck, Kennedy, Lieb and Tasaki introduced valence-bond-solid models: on a graph, put at each site a spin equal to half its degree
and, on each bond, the projection onto maximal total spin of the pair \cite{AKLT87,AKLT88}. For the hexagonal lattice (spin $3/2$,
degree three) a spectral gap was established by combining analytic and numerical methods \cite{LSW20,PW20}, and a preprint of
Kastoryano \cite{Kast26} gives a proof without finite-size spectral computations, by the boundary-state route of \cite{KLP19}: a polymer expansion controls how
the boundary state of a region responds to a cut, this makes ground-space projectors of overlapping regions almost commute, and the
divide-and-conquer recursion of Kastoryano and Lucia \cite{KL18} turns almost commuting projectors into a gap. For uniformly spin-2
models, of degree four, less is known, and most of it is recent and unrefereed. Guo, Pomata and Wei \cite{GPW21} established gaps for
two planar lattices by a criterion evaluated numerically, and report that, with the partition they could compute, it narrowly fails on kagome. For the square lattice,
preprints of Aronow and Lopatto \cite{AL26} and of Zhong \cite{Zh26} claim uniform gaps, on large tori and on open rectangles; the
second is conditional on an estimate of the first, whose proof is computer-assisted. For kagome, an anonymous computer-assisted
certificate \cite{Anon26} claims a gap on tori and on unions of its blocks, and the author's preprint \cite{Class} rests on it and
extends it to the line graph of every bipartite cubic graph of girth at least six. Finally \cite{Uniq} shows that the
frustration-free state is unique with exponentially decaying correlations on the line graph of every infinite connected simple cubic graph.

\paragraph{Projector bounds and boundary operators at degree four.}
A uniform gap on a family of regions gives, through the converse direction of \cite{KL18}, exponential decay of
$\nrm{P_{AB}P_{BC}-P_{ABC}}$ on that family, with no factor depending on the cut. In this sense the gap claims above for open regions contain bounds of
the kind proved here. For open square-lattice rectangles Zhong states one, for overlaps whose two exclusive parts are each at least
$\max(2,h/5)$ wide, with a rate $q<1$ that is not computed \cite{Zh26}; for
kagome one would follow from \cite{Anon26,Class} for unions of blocks, if those claims hold. The bound of this paper is obtained
without a gap, from the boundary state. Of the works above on spin-2 models only \cite{Zh26} controls a boundary state as an operator: for rectangles of bounded aspect
ratio it bounds the boundary operator above and below by a constant multiple of the product of its marginals on one side and on the
other three, with a constant that does not tend to $1$. Numerical evidence that the boundary theory of the square-lattice model is local is in
\cite{MKL20}. We know of no convergent polymer expansion of the boundary state, of the kind used in \cite{Kast26}, for a model with
spin $2$ at every site; the cluster-expansion criterion of \cite{JNY26} is verified on the square lattice only after decoration.

\paragraph{What is new.} We carry the boundary-state route of \cite{Kast26} to the kagome lattice by replacing its expansion with a
contraction. The plan is the one of that paper: remove the interaction across a cut, restore it, absorb the common part of the response
into one operator on boundary sites that no neighbouring region touches, and compare ground spaces through the middle region. What is
new is the estimate that drives it, for a model of degree four on a lattice with triangles.
\begin{itemize}[leftmargin=1.6em]
\item \emph{A single-triangle flow theorem} (Theorem~\ref{thm:flow}). For any finite region of the line graph of a simple cubic graph whose boundary sites are marked subject to two conditions,
 turning on the interaction of one triangle changes the boundary state by a congruence with an operator on a chosen set of response
 sites, up to a relative error bounded by a sum of $\rho^{\text{distance}}$ over the far boundary sites. The bound is uniform in the
 pinning of the far sites; its prefactor depends on the region through a sum over pairs of response and far sites. An operator statement of this type is known at degree four for Ising PEPS
 \cite{Kast26}. Locality of other operator-valued quantities is also known there: of belief-propagation messages for strongly injective
 PEPS \cite{MZMAG26} and, on average, of one-site cavity states for random PEPS \cite{Ch26}. We know of no such statement for an AKLT
 model at degree four, whose site tensors are not injective and whose boundary operators do not commute.
\item \emph{Boundary-state factorization with an exponential rate} (Theorem~\ref{thm:region}). For every rectangular region and every
 zigzag cut, the boundary state is within $e^{\pm\eps}$ of a conjugated product of a left and a right state, with
 $\eps\le C h\rho^{D}$, $h$ the height and $D$ the distance from the cut to the nearer side. The prefactor is linear in the cut and
 independent of the size of the region.
\item \emph{Almost commuting projectors} (Theorem~\ref{thm:main}), the statement displayed in the abstract, proved from the boundary
 state and not through a gap.
\item \emph{The comparison theorem on line graphs} (Theorem~\ref{thm:comparison}). That a two-sided bound on the boundary state of the
 middle region alone controls $\nrm{P_{AB}P_{BC}-P_{ABC}}$, is proved in \cite[Lemma~A.2]{Kast26} for a
 family of regions of the hexagonal model (the lemma states the bound $\eps$; its proof gives $\tanh\eps$); the general criterion for
 injective PEPS, with four boundary states, is \cite[Theorem~10]{KLP19}. We carry the
 argument of that lemma over to line graphs of simple cubic graphs, for arbitrary finite vertex sets whose exclusive parts are not
 joined by an edge, and for any invertible operator on the boundary sites that neither neighbour touches.
\end{itemize}

\paragraph{Why it matters.}
\emph{Degree four.} At degree three, and on some decorated lattices, a cluster expansion converges \cite{KLT88,JNY26,Kast26}; a
recent preprint treats all graphs of maximum degree three without one, and argues that three is the largest degree for
which a gap is uniform over all graphs \cite{De26}. On kagome the shortest loops are triangles, and we know of no convergent expansion. The contraction used here does not need one: it works one vertex at a time, with a rate $\rho$ that is the same for every
simple cubic graph.
\emph{Structure, not only a number.} A finite-size criterion, when it succeeds, gives a lower bound on a gap and, through \cite{KL18},
a bound on projector overlaps; it does not describe the boundary state. A
factorization of boundary states says how the model responds locally to a cut. Through Theorem~\ref{thm:comparison} it gives the
input of the divide-and-conquer recursion \cite{KL18}. Whether it also yields the local indistinguishability of ground states on which stability arguments for gapped
frustration-free systems rest \cite{NSY22,NSY24,JNY26} is not examined here; for the square lattice such a statement is claimed in
\cite{Zh26}.
\emph{No numerics in the argument.} The finite inputs are positive-definiteness checks of small rational matrices and of matrices over
$\mathbb{Q}(\sqrt3,i)$, carried out exactly. Nothing is extrapolated from finite sizes.
\emph{A route that formalises.} Every step is finite-dimensional linear algebra, integer geometry or a finite exact certificate, and
the route has been formalised in Lean as far as Section~\ref{sec:lean} states.

\paragraph{What is not claimed.} No spectral gap. Not the first bound on projector overlaps at degree four, and not that the factor
$h$ is needed: bounds that follow from a gap have none. Section~\ref{sec:recursion} proves the recursion in the form that fits these regions
and records, as Conditional statement~\ref{cs:gap}, what it would give; this version does not assert that statement's conclusion, for
the reasons given there. The constant $C$ of Theorem~\ref{thm:main} is about $10^{208{,}700}$, so the bound
is non-trivial only for overlap widths of order $10^{7}$ and more (of order $10^{6}$ with Proposition~\ref{prop:sharp}): it establishes a rate and explains no measured number. Nothing is
proved about periodic boundary conditions or about perturbations, and no projector bound is proved for regions other than rectangles.

\paragraph{Status.} The flow theorem, the region theorem, the comparison theorem and the
recursion in the form used here have been rederived by a second model family, the first stage blind; two gaps it found in the written
proofs are repaired in this version, and the re-check of the repairs is pending. Lean statements of the main bound for both
orientations are machine-checked, on definitions not yet fully compared with this paper. No person has verified any part.
Sections~\ref{sec:status} and~\ref{sec:lean} give the status of each result.

%======================================================================
\section{Setting and results}\label{sec:results}

\paragraph{Graph and model.} Let $G$ be the hexagonal lattice with vertices $a(q,r)$, $b(q,r)$, $(q,r)\in\Z^2$, where $a(q,r)$ is
joined to $b(q,r)$, $b(q-1,r)$ and $b(q,r-1)$. The kagome lattice is the line graph $L(G)$: its \emph{sites} are the edges of $G$, and
two sites are \emph{bonded} if they share a vertex of $G$. Each vertex $v$ of $G$ carries the triangle $T(v)$ of its three sites, and
every bond lies in exactly one triangle. Each site carries a spin 2, realised as the space $V_2$ of homogeneous polynomials of degree
$4$ in a spinor $(u,v)$ with the $\mathrm{SU}(2)$-invariant inner product. For a bond $b$ let $P_b$ be the projection onto total spin
$4$ of its two sites, and for a finite set $\Lam$ of vertices of $G$ put
\[
 h_v:=\sum_{b\subset T(v)}P_b,\qquad H_\Lam:=\sum_{v\in\Lam}h_v .
\]
This is the AKLT Hamiltonian of the \emph{full-triangle region} of $\Lam$: its sites $X(\Lam)$ are the edges of $G$ with at least one
end in $\Lam$, the \emph{boundary sites} $\bd\Lam$ are those with exactly one end in $\Lam$ (the \emph{inner vertex}), and all bonds of
all triangles $T(v)$, $v\in\Lam$, are present. $P_\Lam$ denotes the orthogonal projection onto $\ker H_\Lam$. For vertex sets,
$H_{\Lam_1}+H_{\Lam_2}=H_{\Lam_1\cup\Lam_2}+H_{\Lam_1\cap\Lam_2}$, and $\Lam\subset\Lam'$ implies $P_\Lam P_{\Lam'}=P_{\Lam'}$.

\paragraph{Cell rectangles.} For an integer rectangle $F=[q_1,q_2]\times[r_1,r_2]$ let
\[
 \Lam(F):=\{a(q,r),\,b(q,r):(q,r)\in F\},
\]
of width $w=q_2-q_1+1$ and height $h=r_2-r_1+1$. Intersections of cell rectangles are cell rectangles of the intersections, and so are
unions when the union of the index rectangles is a rectangle: the algebra of these regions is the algebra of sets. Translations of
$\Z^2$ and the mirror $(q,r)\mapsto(r,q)$ are automorphisms of $G$, so the two orientations of a cut are mirror images of each other;
we treat vertical cuts. A \emph{vertical cut} of $\Lam(F)$ at $q_1<q_0<q_2$ is the zigzag chain $\{a(q_0,r),b(q_0,r):r_1\le r\le r_2\}$
of $2h$ vertices.

\begin{theorem}[Almost commuting projectors]\label{thm:main}
Let $J$ be an integer interval of $h$ points, $q_1'\le q_1\le q_2\le q_2''$, $F'=[q_1',q_2]\times J$, $F''=[q_1,q_2'']\times J$, and
let $d=q_2-q_1+1\ge3$ be the width of the overlap. Then
\[
 \nrm{P_{\Lam(F')}\,P_{\Lam(F'')}-P_{\Lam(F'\cup F'')}}\;\le\;\tanh\!\big(C_W\,h\,\rho^{\lfloor (d-1)/2\rfloor}\big),\qquad \rho=\tfrac{5\sqrt3}{9},
\]
with $C_W=512\sqrt{\kappa_N}/(1-\rho)$, $\sqrt{\kappa_N}=\tfrac{170}{23}\exp\!\big(\tfrac{120}{23}\cdot 31.62\cdot 2913\big)$. The same
holds for the mirror-image pairs. $C_W$ does not depend on $F'$, $F''$.
\end{theorem}

\noindent A sharper form, with $\rho^2=25/27$ in place of $\rho$ and a smaller constant, is Proposition~\ref{prop:sharp}. Theorem~\ref{thm:main} follows from the next two theorems. Let $\rho_\Lam$ denote the \emph{boundary state} of $\Lam$: the positive
operator on the boundary sites of $\Lam$, each carrying a spin~1, defined in Section~\ref{sec:ground}.

\begin{theorem}[Boundary-state factorization for cell rectangles]\label{thm:region}
Let $B=\Lam(F)$, $F=[q_1,q_2]\times J$ of height $h$, let $q_1<q_0<q_2$ and $D=\min(q_0-q_1,\,q_2-q_0)$. Let $\rho_B^0$ be the boundary
state with the $2h$ triangles of the vertical cut at $q_0$ removed. Then $\rho_B^0=M_1\otimes M_2$ with $M_1>0$ on the boundary sites
whose inner vertex lies left of the cut, together with the two boundary sites of the cut, and $M_2>0$ on those whose inner vertex lies
right of it; and there is an invertible operator $Y$ acting only on the top and bottom boundary sites of $B$, the two corner sites
(the bottom site at $a(q_1,r_1)$ and the top site at $b(q_2,r_2)$) excepted, such that
\[
 e^{-\eps}\,Y\rho_B^0Y^\dagger\;\le\;\rho_B\;\le\;e^{\eps}\,Y\rho_B^0Y^\dagger,\qquad \eps\le C_W\,h\,\rho^{D}.
\]
The same $Y$ serves when the left and right boundary sites and the two corner sites are pinned at any nodes of the $14$-point rule of
Section~\ref{sec:flow} instead of being quantised.
\end{theorem}

\begin{theorem}[Comparison through the middle region]\label{thm:comparison}
Let $\Lam_1,\Lam_2$ be finite sets of vertices of a simple cubic graph $G$, $B=\Lam_1\cap\Lam_2\neq\emptyset$, $A'=\Lam_1\setminus B$,
$C'=\Lam_2\setminus B$, and suppose no edge of $G$ joins $A'$ to $C'$. Let $L$ (resp.\ $R$) be the boundary sites of $B$ whose outer
end is in $A'$ (resp.\ $C'$) and $T_0$ the others. Let $\bd B=D_1\cup D_2$ be a partition with $L\subset D_1$, $R\subset D_2$, let
$M_1>0$ act on the sites $D_1$, $M_2>0$ on $D_2$, let $Y$ be an invertible operator on the sites $T_0$, and $\sigma=Y(M_1\otimes M_2)Y^\dagger$.
If $e^{-\eps}\sigma\le\rho_B\le e^{\eps}\sigma$, then
\[
 \nrm{P_{\Lam_1}P_{\Lam_2}-P_{\Lam_1\cup\Lam_2}}\le\tanh\eps .
\]
\end{theorem}

\noindent Only the boundary state of $B$ enters the hypothesis; $\Lam_1$ and $\Lam_2$ are arbitrary apart from the absence of an edge
between their exclusive parts. The proof, in Section~\ref{sec:comparison}, follows that of \cite[Lemma~A.2]{Kast26}.
Theorem~\ref{thm:region} is obtained from the flow theorem, stated next in the form used. Its notions
(region, source, response and far sites, the weight $w$, the node average $\E_c$, $M_t(c)$) are defined in Section~\ref{sec:flow}. There
$M_0(c)$ and $M_1(c)$ are the operators $M_t(c)$ at $t=0,1$, not the factors $M_1$, $M_2$ of Theorems~\ref{thm:region}
and~\ref{thm:comparison}; and $F$ is the set of far sites, not an index rectangle. Throughout, $\rho$ without a subscript is the
rate $5\sqrt3/9$, and $\rho_\Lam$, $\rho_B$, $\rho_B^0$ are boundary states.

\begin{theorem}[Single-triangle flow]\label{thm:flow}
Let $G$ be a simple cubic graph and $(S,v,Q,F)$ a region: a finite vertex set $S$, a source $v\in S$, and a marking of the stubs of $S$
as response sites $Q$, far sites $F$ or free, such that \textup{(R1)} $v$ carries no far site and at most one response site, and
\textup{(R2)} a vertex with a response site carries no other response or far site. For $t\in[0,1]$ let $M_t(c)$ be the boundary
operator on the response sites when the triangle of $v$ carries the weight $1-t+tw$ and the far sites are pinned at $c$, let
$S_t=\E_cM_t(c)$ and $K(t)=(S_1-S_0)S_t^{-1}$. Then for every pinning $c$ of the far sites at nodes and every $t\in[0,1]$,
\begin{gather*}
 -\delta\,M_t(c)\;\le\;\big(M_1(c)-M_0(c)\big)-\tfrac12\big(K(t)M_t(c)+M_t(c)K(t)^\dagger\big)\;\le\;\delta\,M_t(c),\\
 \delta=64\sqrt{\kappa}\sum_{j\in F}\rho^{\dist(u_j,v)},\qquad
 \kappa=\big(\tfrac{170}{23}\big)^2\exp\!\Big(\tfrac{240}{23}\,C_1\sum_{q\in Q,\,u_q\ne v}\ \sum_{j\in F}\rho^{\dist(u_q,u_j)}\Big),\qquad C_1<31.62,
\end{gather*}
where $u_j$ and $u_q$ are the inner vertices of the far site $j$ and the response site $q$, and $\dist$ is the graph distance in $G$.
\end{theorem}

\noindent A pinned operator $M_t(c)$ can vanish, for instance when two far sites at one vertex are pinned at the same node, while
$S_t>0$; the inequalities then read $0\le0\le0$. Only $S_t$ is ever inverted, here and in Section~\ref{sec:region}.

\noindent A version of Theorem~\ref{thm:flow} for all unit-vector pinnings of the far sites holds with $188$ in place of $64$ and a
different $\kappa$, given two results of \cite{Uniq} (Remark~\ref{rem:sphere}). Theorems~\ref{thm:main} and~\ref{thm:region} do not need it.

%======================================================================
\section{Ground spaces and boundary states}\label{sec:ground}

For a bond $b=\{x,y\}$ put $\Delta_b=u_xv_y-v_xu_y$, and for a finite vertex set $\Lam$ let $\xiL_\Lam$ be the product of $\Delta_b$ over all
bonds of all triangles $T(v)$, $v\in\Lam$. A site with both ends in $\Lam$ lies in four of these bonds and a boundary site in two.

\begin{lemma}[Kennedy--Lieb--Tasaki \cite{KLT88}]\label{lem:KLT}
Let $X\supset X(\Lam)$ be a finite set of sites. Then $\ker H_\Lam=\{\xiL_\Lam f\}$, where $f$ ranges over the polynomials of degree $2$ in the
spinor of each boundary site, degree $4$ in each site of $X\setminus X(\Lam)$, and degree $0$ in the other sites.
\end{lemma}
\begin{proof}
Multiplication by $\Delta_{xy}$ is an injective $\mathrm{SU}(2)$-map from $V_{3/2}\otimes V_{3/2}$ into $V_2\otimes V_2$; its image contains
total spins at most $3$ and has dimension $16=25-9$, so it is $\ker P_{xy}$. Hence $\Psi\in\ker P_b$ if and only if $\Delta_b$ divides
$\Psi$, coefficientwise in the other variables. The $\Delta_b$ are irreducible and pairwise non-associate and the polynomial ring is
factorial, so $\Psi$ lies in all $\ker P_b$ if and only if $\xiL_\Lam$ divides $\Psi$; the kernel of a sum of projections is the
intersection of their kernels.
\end{proof}

\begin{definition}[Boundary state]\label{def:rho}
Let $F_{\bd\Lam}=\bigotimes_{x\in\bd\Lam}V_1$ and $V_\Lam f=\xiL_\Lam f$. The boundary state is $\rho_\Lam:=V_\Lam^\dagger V_\Lam$, a positive
definite operator on $F_{\bd\Lam}$.
\end{definition}

Let $w_v$ be the product of $1-n_x\!\cdot n_y$ over the three bonds of $T(v)$, a function of three unit vectors, and let
$\bar Z_\Lam(\eta)$ be the integral of $\prod_{v\in\Lam}w_v$ over the spins of the interior sites, with the boundary sites pinned at
$\eta$; all factors are kept, also those between two boundary sites at one vertex. For a bounded function $a$ of the boundary spins let
$T[a]$ be its coherent-state quantisation, $\langle f,T[a]g\rangle=\int a(\eta)\,\overline{f(\zeta(\eta))}\,g(\zeta(\eta))\,\dd\eta$.

\begin{lemma}\label{lem:rho}
$\rho_\Lam=2^{-3|\Lam|}\,T[\bar Z_\Lam]$. With $P(n)=\tfrac12(1-nn^{T}+n\!\cdot\! S)$ on $\C^3$, $(S_k)_{ab}=-i\epsilon_{kab}$, there is one
unitary $U:V_1\to\C^3$ with $U^{\otimes}\,T[a]\,U^{\otimes\dagger}=\int a(\eta)\bigotimes_x3P(\eta_x)\,\dd\eta$ for every $a$.
\end{lemma}
\begin{proof}
$\langle \xiL f,\xiL g\rangle=\int|\xiL|^2\bar fg$ over all sites, $|\Delta_{xy}|^2=(1-n_x\!\cdot n_y)/2$ at coherent vectors, there are $3|\Lam|$
bonds, and $f,g$ do not depend on the interior sites; integrate these first. For the second statement, $T[a]=\int a\,|e_\eta\rangle\langle
e_\eta|$ with $e_n$ the coherent vector of $V_1$, and $U$ is defined on the monomial basis so that $Ue_n=\sqrt3\,p_n$ with $P(n)=|p_n\rangle\langle p_n|$.
\end{proof}

\noindent From here on we use the quantisation on $\C^3$, write $T$ for it, and do not distinguish $\rho_\Lam$ from $U^{\otimes}\rho_\Lam U^{\otimes\dagger}$.
Loewner inequalities and congruences are unaffected.

%======================================================================
\section{The comparison theorem}\label{sec:comparison}

The argument is that of \cite[Lemma~A.2]{Kast26}: divisibility of ground states by the singlet factors of each region, a tensor
structure of the two constraint spaces, an operator on untouched boundary sites that preserves both, and the angle between two subspaces
that are orthogonal in a reference metric. It is written here for line graphs of cubic graphs and general vertex sets.

\begin{proof}[Proof of Theorem~\ref{thm:comparison}]
Put $\Lam_{12}=\Lam_1\cup\Lam_2$, $X=X(\Lam_{12})$, $E_A=X(\Lam_1)\setminus X(B)$, $E_C=X(\Lam_2)\setminus X(B)$. A site in both would join $A'$ to $C'$,
so $X=X(B)\cup E_A\cup E_C$ is a disjoint union. Let $\mathcal K=F_{\bd B}\otimes F_{E_A}\otimes F_{E_C}$, with degree $4$ at the sites of
$E_A$, $E_C$, and $Vf=\xiL_Bf$. By Lemma~\ref{lem:KLT}, $V$ maps $\mathcal K$ onto $\ker H_B$, isometrically for
$\langle f,g\rangle_\rho:=\langle f,(\rho_B\otimes1)g\rangle$.

\emph{Step 1: the two subspaces are tensor factors.} Let $\xiL_{A'}$ be the product of $\Delta_b$ over the bonds at vertices of $A'$. Its
sites have an end in $A'$, so they lie in $L\cup E_A$; and $\xiL_{\Lam_1}=\xiL_B\xiL_{A'}$. By Lemma~\ref{lem:KLT}, $Vf\in\ker H_{\Lam_1}$ if
and only if $\xiL_{A'}$ divides $f$, and a polynomial in the variables of $L\cup E_A$ divides $f$ if and only if it divides every
coefficient of $f$ in the monomials of the other variables. Hence
\[
 V^{-1}(\ker H_{\Lam_1})=U_A:=U_L\otimes F_{T_0}\otimes F_R\otimes F_{E_C},\qquad U_L\subset F_L\otimes F_{E_A},
\]
and likewise $V^{-1}(\ker H_{\Lam_2})=U_C:=F_L\otimes F_{E_A}\otimes F_{T_0}\otimes U_R$, and $V^{-1}(\ker H_{\Lam_{12}})=U_0:=U_A\cap U_C$.

\emph{Step 2: orthogonality in the reference form.} Let $M=M_1\otimes M_2\otimes1$ on $\mathcal K$. In the inner product
$\langle f,Mg\rangle$ the orthogonal projections onto $U_A$ and $U_C$ act on complementary tensor factors, because $L\subset D_1$ and
$R\subset D_2$. They commute, their product is the projection onto $U_0$, and therefore $f\in U_A$, $g\in U_C$, both $M$-orthogonal to
$U_0$, are $M$-orthogonal to each other. Now $\langle f,g\rangle_\sigma:=\langle f,(\sigma\otimes1)g\rangle=\langle Y^\dagger f,MY^\dagger
g\rangle$, and $Y^\dagger$ acts on the factor $F_{T_0}$ only, so it maps each of $U_A$, $U_C$, $U_0$ onto itself. Hence:
\begin{equation}\label{eq:star}
 f\in U_A,\ g\in U_C,\ \text{both $\sigma$-orthogonal to $U_0$}\quad\Longrightarrow\quad\langle f,g\rangle_\sigma=0 .
\end{equation}

\emph{Step 3: the angle.} Let $f\in U_A$, $g\in U_C$ be nonzero and $\rho$-orthogonal to $U_0$, and let $f',g'$ be their components
$\sigma$-orthogonal to $U_0$. For complex $\alpha,\beta$ the vector $z=\alpha f+\beta g$ is $\rho$-orthogonal to $U_0$, and
$z'=\alpha f'+\beta g'$ differs from it by an element of $U_0$ and is its $\sigma$-orthogonal part. By \eqref{eq:star} and the hypothesis,
\[
 e^{-\eps}\big(|\alpha|^2\nrm{f'}_\sigma^2+|\beta|^2\nrm{g'}_\sigma^2\big)\le e^{-\eps}\nrm{z}_\sigma^2\le\nrm{z}_\rho^2\le\nrm{z'}_\rho^2
 \le e^{\eps}\big(|\alpha|^2\nrm{f'}_\sigma^2+|\beta|^2\nrm{g'}_\sigma^2\big).
\]
So the Gram matrix $N$ of $(f/\nrm{f'}_\sigma,\,g/\nrm{g'}_\sigma)$ in $\langle\cdot,\cdot\rangle_\rho$ has eigenvalues
$\mu_1\le\mu_2$ in $[e^{-\eps},e^{\eps}]$, and
\[
 \frac{|\langle f,g\rangle_\rho|^2}{\nrm{f}_\rho^2\nrm{g}_\rho^2}=1-\frac{\mu_1\mu_2}{N_{11}N_{22}}\le1-\frac{4\mu_1\mu_2}{(\mu_1+\mu_2)^2}
 =\Big(\frac{\mu_2-\mu_1}{\mu_2+\mu_1}\Big)^{2}\le\tanh^2\eps .
\]

\emph{Step 4.} $P_{\Lam_1}P_{\Lam_2}-P_{\Lam_{12}}=(P_{\Lam_1}-P_{\Lam_{12}})(P_{\Lam_2}-P_{\Lam_{12}})$, a product of the projections onto
$\ker H_{\Lam_1}\ominus\ker H_{\Lam_{12}}$ and $\ker H_{\Lam_2}\ominus\ker H_{\Lam_{12}}$. Its norm is the supremum of $|\langle\psi,\varphi\rangle|$ over unit vectors of the two ranges,
which lie in $\ker H_B=V\mathcal K$; $V$ is isometric from $\langle\cdot,\cdot\rangle_\rho$, and Step~3 applies.
\end{proof}

\begin{remark}\label{rem:Y}
The operator $Y$ cannot be allowed to act on all boundary sites: if it could, one could take $\sigma=\rho_B$ and $\eps=0$, and the
conclusion would be false already for three triangles in a row, where the left side is $0.1986$. The restriction to $T_0$ is more than
is needed: an action of $Y$ confined to one side can be absorbed into $M_1$ or $M_2$. The constant is sharp for the underlying statement
about two inner products; a $2\times2$ block attains $\tanh\eps$. Both remarks are due to the check recorded in Section~\ref{sec:status}.
\end{remark}

%======================================================================
\section{The single-triangle flow theorem}\label{sec:flow}

\paragraph{The rule.} Let $N$ be the $14$ points $\pm e_k$ (weight $1/15$) and $(\pm1,\pm1,\pm1)/\sqrt3$ (weight $3/40$) of the sphere, and
$\E_n$ the corresponding average. The rule is exact for polynomials of degree at most $5$. In a region weight a spin occurs with degree
at most $2$ per vertex, hence at most $4$ at an internal site or at a quantised stub and $2$ at a free stub, so every node sum that
defines a boundary operator below equals the sphere integral. Put $w(a,b,c)=(1-a\!\cdot\! b)(1-b\!\cdot\! c)(1-c\!\cdot\! a)$,
$p_t=1-t+tw$, and for a finite set $Q$ of sites $T_Q[f]=\E_\tau f(\tau)\bigotimes_{q\in Q}3P(\tau_q)$ on $(\C^3)^{\otimes Q}$.

\paragraph{Regions.} A \emph{stub} of a finite vertex set $S$ is a site with exactly one end in $S$. A \emph{region} $(S,v,Q,F)$ is as in
Theorem~\ref{thm:flow}. Its weight is $Z_t(\tau;c)=\E\big[p_t(v)\prod_{u\in S,\,u\ne v}w_u\big]$, the average being over the spins of the
internal sites and free stubs, with the response sites at $\tau$ and the far sites at $c$; all factors are kept. Then
$M_t(c)=T_Q[Z_t(\cdot;c)]$, which is affine in $t$.

\paragraph{The proof in outline.} The full proof is Appendix~\ref{app:flow}. Its steps are these.
\begin{enumerate}[leftmargin=1.8em]
\item \emph{Operator instances and an operator chi-square.} Mark one stub as a root with value $s$, and let $M(s)$ be the boundary
 operator as a function of $s$, $S=\E_sM(s)$, $k=S^{-1}\E_s\,\dd M(s)$, $R(s)=\dd M(s)-M(s)k$ and
 $X=\E_sR(s)^\dagger M(s)^{-1}R(s)$, where $\dd M$ is the derivative in $t$. $X$ measures how far the logarithmic derivative of the
 boundary operator is from a single operator $k$ common to all root values.
\item \emph{Contraction.} Moving the root one vertex away from the source multiplies the bound on $X$ relative to $S$ by at most
 $\rho^2=25/27$. This rests on three one-vertex inequalities, with constants $1/3$ (both other sites of the root vertex internal, or
 one internal and one free) and $4/15$ (a pinned or a quantised third site; $40/81$ also suffices and is the value in one Lean file), each certified by an exact finite computation, on a chain rule for two children, and on comparisons of
 masses with constants from two further exact checks.
\item \emph{The source.} At the source vertex, $X\le16\,S$. Together: $X\le16\,\rho^{2\dist(r,v)}S$ for the root vertex $r$.
\item \emph{From the average to every node.} When the root vertex is not the source: at every node $s$, $R(s)^\dagger M(s)^{-1}R(s)\le256\,x^2M(s)$ whenever $X\le x^2S$.
\item \emph{Freeing far sites.} Freeing a set of far sites changes $M_t(c)$ by a factor between two positive numbers whose ratio is at
 most $\kappa$. This uses a bound on how much one pin can change a classical message, proved by the same induction
 (constant $C_1$).
\item \emph{Telescoping.} $M_t(c)^{-1}\dd M(c)-k_t$ is a sum over the far sites $j$ of the centred logarithmic derivatives of instances
 rooted at $j$, each of size at most $64\sqrt\kappa\,\rho^{\dist(u_j,v)}$ by steps 2 to 5.
\end{enumerate}

\begin{remark}[All classical pins]\label{rem:sphere}
With the three contraction inequalities certified on the sphere instead of at the nodes, and with Corollary~8.6 and Lemma~4.3 of
\cite{Uniq} in place of step~5's internal bound, the statement of Theorem~\ref{thm:flow} holds for every pinning of the far sites at
unit vectors, with $\delta=188\sqrt{\kappa_d}\sum_{j\in F}\rho^{\dist(u_j,v)}$ and
$\kappa_d=(800/23)^2\exp\!\big(\tfrac{240}{23}C_H\sum_{q\in Q}\rho^{d_q}\big)$, $C_H<22016$, $d_q$ the distance from $u_q$ to the nearest
vertex with a far site. This is the form in which the theorem was first proved. For boundary states only node pinnings are needed, by
exactness of the rule.
\end{remark}

%======================================================================
\section{From one triangle to a cut}\label{sec:region}

\begin{proposition}[Any region and cut]\label{prop:cut}
Let $G$ be a simple cubic graph, $B$ a finite vertex set, $\mathrm{col}=\{v_1,\dots,v_m\}\subset B$, and $\bd B=F_{\rm far}\cup Q$ a
partition such that \textup{(G1)} no vertex of $\mathrm{col}$ carries a site of $F_{\rm far}$ and each carries at most one boundary site,
and \textup{(G2)} a vertex with a site of $Q$ carries no other boundary site. Let $\rho_B^0$ be the operator on the boundary sites of $B$ obtained from
$\rho_B=2^{-3|B|}T[\bar Z_B]$ by replacing the weights of the triangles of $\mathrm{col}$ by $1$; the normalisation $2^{-3|B|}$ is kept, and
the boundary sites of $\mathrm{col}$ then carry the identity. Let
\[
 \Sigma_F=\max_{v\in\mathrm{col}}\sum_{j\in F_{\rm far}}\rho^{\dist(v,u_j)},\qquad
 \Sigma_{QF}=\sum_{q\in Q}\sum_{j\in F_{\rm far}}\rho^{\dist(u_q,u_j)} .
\]
Then there is an invertible $Y$ on the sites $Q$, the same for every node pinning of $F_{\rm far}$, with
\[
 e^{-\eps}Y\rho_B^0Y^\dagger\le\rho_B\le e^{\eps}Y\rho_B^0Y^\dagger,\qquad
 \eps\le64\,m\,\Sigma_F\,\tfrac{170}{23}\exp\!\big(\tfrac{120}{23}\,31.62\,\Sigma_{QF}\big).
\]
\end{proposition}
\begin{proof}
\emph{Segments.} For $i=1,\dots,m$ let $S_i=(B\setminus\mathrm{col})\cup\{v_1,\dots,v_i\}$ with source $v_i$. Its stubs are the boundary
sites of $B$ with inner vertex in $S_i$, marked as given, and the sites from $S_i$ to absent vertices of $\mathrm{col}$, marked free. A
site between two absent vertices carries no factor; a boundary site of an absent vertex is in $Q$ by (G1), carries no factor, and its
state is the identity. Condition (R1) is (G1) and (R2) is (G2). Theorem~\ref{thm:flow} gives $K_i(t)$ with remainder at most
$\delta'=64\sqrt\kappa\,\Sigma_F$, $\sqrt\kappa\le\tfrac{170}{23}\exp(\tfrac{120}{23}\,31.62\,\Sigma_{QF})$.

\emph{Integration.} This is the transport of \cite[Theorem~1]{Kast26}, here in closed form. With $S_t=S_0+t\Delta$, $C=S_0^{1/2}$ and $X=C^{-1}\Delta C^{-1}$, put $V(t)=C(1+tX)^{-1/2}C^{-1}$. Then $V(0)=1$ and
$V'=-\tfrac12VK_i(t)$. For a vector $\chi$ and a fixed pinning, $f(t)=\langle\chi,VM_tV^\dagger\chi\rangle\ge0$ has
$f'=\langle V^\dagger\chi,(\dd M-\tfrac12(K_iM_t+M_tK_i^\dagger))V^\dagger\chi\rangle$, so $|f'|\le\delta'f$ and
$e^{-\delta'}f(0)\le f(1)\le e^{\delta'}f(0)$ (also when $M_t$ vanishes for this pinning: then $f\equiv0$). With $Y_i=V(1)^{-1}=C(1+X)^{1/2}C^{-1}$, which does not depend on the pinning,
$e^{-\delta'}Y_iM_0Y_i^\dagger\le M_1\le e^{\delta'}Y_iM_0Y_i^\dagger$.

\emph{Gluing.} All variables of $B$ are kept in every segment, and integrands are compared. In segment $i$ at $t=0$ the triangle of
$v_i$ has weight $1$, so the integrand is the product of the weights of the triangles of $S_{i-1}$. The sites of $v_i$ are of three
kinds. A site to a present vertex $u$ is an integrated variable that occurs in the weight of $u$ only, exactly as the free stub of $u$
towards $v_i$ in segment $i-1$. A site to a vertex of $\mathrm{col}$ not yet restored occurs in no weight and integrates to $1$, in both
segments. The boundary site of $v_i$, if there is one, is in $Q$, carries no factor, and its state is the identity, in both segments.
Hence, for every pinning, the operator of segment $i$ at $t=0$ is that of segment $i-1$ at $t=1$. (Only a variable that occurs in no
weight integrates to $1$; a site shared with a present triangle does not, since $\E_x\,w(x,e_z,-e_z)=4/3$.) For $i=1$ it is the operator with all triangles of $\mathrm{col}$ removed, and for $i=m$, $t=1$ all
triangles are present. Congruences preserve the order, so $Y=Y_m\cdots Y_1$ and $\eps=m\delta'$. Quantising the far sites multiplies
by $\bigotimes_j3P(c_j)\ge0$ and averages over $c$; the factor $2^{-3|B|}$ is common to both sides.
\end{proof}

\begin{lemma}[Geometry of cell rectangles]\label{lem:geo}
Let $F=[q_1,q_2]\times[r_1,r_2]$.
\textup{(a)} Every edge of $G$ changes $(q,r)$ by $0$ or by one unit in one coordinate; hence $\dist\ge|\Delta q|+|\Delta r|$.
\textup{(b)} The boundary sites of $\Lam(F)$ are: left, at $a(q_1,r)$; right, at $b(q_2,r)$; bottom, at $a(q,r_1)$; top, at $b(q,r_2)$.
Exactly two vertices carry two of them: $a(q_1,r_1)$ and $b(q_2,r_2)$.
\textup{(c)} For an aligned pair as in Theorem~\ref{thm:main}, $B=\Lam([q_1,q_2]\times J)$, no edge joins $A'$ to $C'$, $L$ is the set of
left sites of $B$ and $R$ the set of right sites (or empty), and $T_0$ contains all top and bottom sites.
\textup{(d)} For $q_1<q_0<q_2$ the vertical cut at $q_0$ separates the cells left of $q_0$ from those right of it, and with the
triangles of the cut removed the boundary state is a product $M_1\otimes M_2$ as in Theorem~\ref{thm:region}.
\end{lemma}
\begin{proof}
(a), (b) and (c) are read off from the adjacency $a(q,r)\sim b(q,r),b(q-1,r),b(q,r-1)$. (d): with the cut removed, every remaining
triangle weight is at a vertex left or right of the cut, and no site has one end on each side, so the weight is a product of a function
of the sites on the left and one of the sites on the right; the quantisation of a product of functions of disjoint sets of sites is the
tensor product, and it is positive definite for a nonnegative continuous function that is not identically zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:region}]
Apply Proposition~\ref{prop:cut} with $\mathrm{col}$ the vertical cut ($m=2h$), $F_{\rm far}$ the left and right sites together with the
bottom site at $a(q_1,r_1)$ and the top site at $b(q_2,r_2)$, and $Q$ the other top and bottom sites. (G1): the sites of $a(q_0,r)$ go to
$b(q_0,r)$ in the cut, to $b(q_0-1,r)$ inside $B$, and to $b(q_0,r-1)$, which is in the cut or is a bottom site in $Q$; similarly for
$b(q_0,r)$. (G2): by Lemma~\ref{lem:geo}(b) the two vertices with two boundary sites carry far sites only. By Lemma~\ref{lem:geo}(a),
\[
 \Sigma_F\le(\rho^{q_0-q_1}+\rho^{q_2-q_0})\Big(\sum_{n\in\Z}\rho^{|n|}+1\Big)\le\frac{4\rho^{D}}{1-\rho},\qquad
 \Sigma_{QF}\le\frac{4}{(1-\rho)^2}+\frac{4}{1-\rho}=1458+840\sqrt3<2913 .
\]
So $\eps\le 2h\cdot64\cdot4\,\rho^D\sqrt{\kappa_N}/(1-\rho)=C_Wh\rho^D$. The product form of $\rho_B^0$ is Lemma~\ref{lem:geo}(d).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $q_0=q_1+\lfloor(d-1)/2\rfloor$, so that $D=\lfloor(d-1)/2\rfloor\ge1$. Theorem~\ref{thm:region} gives the hypothesis of
Theorem~\ref{thm:comparison} with $D_1$ the boundary sites of $B$ with inner vertex left of the cut or in it and $D_2$ the others: $L\subset D_1$ and
$R\subset D_2$ by Lemma~\ref{lem:geo}(c), and $Y$ acts on top and bottom sites, which are in $T_0$.
\end{proof}

\paragraph{A sharper form for cell rectangles.} The proof above estimates distances by $|\Delta q|+|\Delta r|$. On the hexagonal
lattice one cell costs two edges, and using this doubles the rate and lowers the constant. Theorem~\ref{thm:main} is kept as stated
because its proof is the one rederived by a second model family; the status of the next two statements is given in
Section~\ref{sec:status}.

\begin{lemma}[Three heights]\label{lem:heights}
Put $H(a(q,r))=2q$, $H_r(a(q,r))=2r$, $H_k(a(q,r))=2(q+r)$, and one more in each case at $b(q,r)$. Every edge of $G$ changes each of the
three functions by exactly one. Hence $\dist(u,w)\ge M(u,w)$, the largest of $|\Delta H|$, $|\Delta H_r|$, $|\Delta H_k|$ between $u$
and $w$.
\end{lemma}
\begin{proof}
From $a(q,r)$ the three edges go to $b(q,r)$, $b(q-1,r)$ and $b(q,r-1)$, where $(H,H_r,H_k)$ changes by $(+1,+1,+1)$, $(-1,+1,-1)$ and
$(+1,-1,-1)$.
\end{proof}

\begin{proposition}[Sharper form]\label{prop:sharp}
In Theorem~\ref{thm:region} the bound on $\eps$ can be replaced by
\[
 \eps\;\le\;C_3\,h\,(D+27)\Big(\frac{25}{27}\Big)^{D},\qquad C_3=256\cdot\tfrac{170}{23}\exp\!\big(\tfrac{120}{23}\cdot31.62\cdot1077\big),
\]
and in Theorem~\ref{thm:main}, with $D=\lfloor(d-1)/2\rfloor$,
\[
 \nrm{P_{\Lam(F')}\,P_{\Lam(F'')}-P_{\Lam(F'\cup F'')}}\;\le\;\tanh\!\Big(C_3\,h\,(D+27)\Big(\frac{25}{27}\Big)^{D}\Big),
\]
also for the mirror-image pairs. Here $25/27=\rho^2$, and $C_3\,(D+27)\,\rho^{2D}\le C_W\,\rho^{D}$ for every $D\ge0$, so these bounds
imply those of Theorems~\ref{thm:region} and~\ref{thm:main}.
\end{proposition}
\begin{proof}
Write $y=25/27=\rho^2$, so that $\sum_{n\ge0}y^n=27/2$ and $\sum_{n\ge1}y^n=25/2$. By Lemma~\ref{lem:heights}, $\rho^{\dist(u,w)}\le y^{n}$
when $M(u,w)\ge2n$ and $\le\rho\,y^{n}$ when $M(u,w)\ge2n+1$. We bound the two sums of Proposition~\ref{prop:cut} for the data of the
proof of Theorem~\ref{thm:region}: the far sites have inner vertices $a(q_1,r)$ and $b(q_2,r)$, $r\in J=[r_1,r_2]$, with $a(q_1,r_1)$
and $b(q_2,r_2)$ counted twice, and the response sites have inner vertices $a(q,r_1)$, $q_1<q\le q_2$, and $b(q,r_2)$, $q_1\le q<q_2$.

\emph{$\Sigma_F$.} Let $v$ be a vertex of the cut at $q_0$ and $d'=q_0-q_1\ge D$. If $v=a(q_0,r')$, then for the far vertex $a(q_1,r)$
with $s=r'-r$ the three height differences are $2d'$, $2s$ and $2(d'+s)$, so $M\ge2\max(d',|s|,|d'+s|)$. The $d'+1$ values
$-d'\le s\le0$ contribute at most $y^{d'}$ each, the values $s>0$ at most $y^{d'+s}$, and the values $s<-d'$ at most $y^{|s|}$; the sum
over $r$ is at most $y^{d'}(d'+1+\tfrac{25}{2}+\tfrac{25}{2})=y^{d'}(d'+26)$, and with the second copy of the corner, at most
$y^{d'}(d'+27)$. If $v=b(q_0,r')$ the differences are $2d'+1$, $2s+1$ and $2(d'+s)+1$; the same three ranges give
$\rho\,y^{d'}(d'+1+\tfrac{25}{2}+\tfrac{27}{2})$, and with the corner $\rho\,y^{d'}(d'+28)\le y^{d'}(d'+27)$, because $28\rho\le27$. The
right column is the same with $d'=q_2-q_0$ and the two cases exchanged. Since $(n+27)y^{n}$ decreases in $n$, each column contributes at
most $(D+27)y^{D}$, and
\[
 \Sigma_F\le2\,(D+27)\,y^{D}.
\]

\emph{$\Sigma_{QF}$.} Take a response vertex $a(q,r_1)$ and put $i=q-q_1\ge1$, $i'=q_2-q\ge0$, $n=r-r_1\ge0$. Against $a(q_1,r)$ the
differences of $H$ and $H_r$ give $M\ge2\max(i,n)$; for fixed $i$ the sum over $n$ is at most $y^{i}(i+\tfrac{27}{2})$, and
$\sum_{i\ge1}y^{i}(i+\tfrac{27}{2})=\tfrac{675}{2}$. The second copy of $a(q_1,r_1)$ adds at most $\sum_{i\ge1}y^{i}=\tfrac{25}{2}$.
Against $b(q_2,r)$ the difference of $H_k$ is $2(i'+n)+1$, which gives at most $\rho\,(\tfrac{27}{2})^2$, and the second copy of
$b(q_2,r_2)$, through $H$, at most $\tfrac{27}{2}\rho$. The response vertices $b(q,r_2)$ give the same four numbers with left and right
exchanged. Hence
\[
 \Sigma_{QF}\le2\Big(\frac{675}{2}+\frac{25}{2}\Big)+2\rho\Big(\frac{729}{4}+\frac{27}{2}\Big)=700+\frac{435}{2}\sqrt3<1077,
\]
the last step because $435^2\cdot3=567675<754^2$.

\emph{Conclusion.} Proposition~\ref{prop:cut} with $m=2h$ gives $\eps\le64\cdot2h\cdot2(D+27)y^{D}\cdot\tfrac{170}{23}
\exp(\tfrac{120}{23}\,31.62\cdot1077)=C_3\,h\,(D+27)\,y^{D}$, with the same $Y$ and the same product form. The bound on the projections
follows as in the proof of Theorem~\ref{thm:main}, and the mirror image by the automorphism $(q,r)\mapsto(r,q)$. Finally
$(D+27)\rho^{D}\le27$ for $D\ge0$, again because $28\rho\le27$, and $C_W/C_3\ge2/(1-\rho)>52$, so
$C_3(D+27)\rho^{2D}\le C_W\rho^{D}$.
\end{proof}

\noindent The estimate of Lemma~\ref{lem:heights} is not wasteful: an enumeration from the two vertices of one cell found $\dist=M$ for
every vertex within distance $40$, which by translation covers every pair at distance at most $40$. What remains large is the exponent $\tfrac{120}{23}\cdot31.62\cdot\Sigma_{QF}$, which comes from the flow theorem.

\begin{remark}[Other families]\label{rem:families}
Proposition~\ref{prop:cut} is not tied to cell rectangles. For the regions of \cite{Kast26}, the vertices of the faces of an index
rectangle enlarged by a hexagonal halo of any radius, no vertex carries two boundary sites and a zigzag cut satisfies (G1) and (G2). The
write-ups for these families bound the two sums by the same method, with cuts and constants of their own: the number $2913$ in
$C_W$ is for cell rectangles only, and with a halo of radius $s$ the overlaps of a decomposition are disjoint only when
the index rectangles are separated by at least $2s+2$. These extensions are not used here and have not been checked by a second model
family. The halo serves the polymer expansion of
\cite{Kast26} and is not needed here, which is why we use cell rectangles. Brick-wall windows, with an armchair cut, are a third
example; they belong to neither family.
\end{remark}

%======================================================================
\section{The recursion, and what it would give}\label{sec:recursion}

The recursion of \cite{KL18} is stated there for all subsets of boxes of a lattice. For a family of rectangles it cannot be quoted as
printed, but its proof applies. We state it for sets of positive terms.

Let $(h_i)_{i\in I}$ be positive semidefinite operators, each on finitely many sites, and for finite $E\subset I$ let $H_E=\sum_{i\in E}h_i$,
$P_E$ the projection onto $\ker H_E$, $\lambda_E$ the smallest nonzero eigenvalue of $H_E$ (defined when $H_E\ne0$; sets with $H_E=0$ are left out of the infima below), and
$\delta(E_1,E_2)=\nrm{P_{E_1}P_{E_2}-P_{E_1\cup E_2}}$. Then $E_1\subset E_2$ implies $P_{E_1}P_{E_2}=P_{E_2}$, and
$H_{E_1}+H_{E_2}=H_{E_1\cup E_2}+H_{E_1\cap E_2}$.

\begin{lemma}\label{lem:qf}
$(1-2\delta(E_1,E_2))(1-P_{E_1\cup E_2})\le(1-P_{E_1})+(1-P_{E_2})$.
\end{lemma}
\begin{proof}
For projections $P,Q$: $(P-Q)^2=P+Q-PQ-QP\le1$, that is, $1\le(1-P)+(1-Q)+PQ+QP$. Take $P=P_{E_1}$, $Q=P_{E_2}$ and conjugate
with $\Pi=1-P_{E_1\cup E_2}$. Since $P_{E_1\cup E_2}\le P,Q$, we have $\Pi(1-P)\Pi=1-P$, $\Pi(1-Q)\Pi=1-Q$ and
$\Pi PQ\,\Pi=PQ-P_{E_1\cup E_2}=:D$, with $D=\Pi D\Pi$ and $\nrm{D}=\delta(E_1,E_2)$. So
$\Pi\le(1-P)+(1-Q)+D+D^\dagger\le(1-P)+(1-Q)+2\delta\,\Pi$.
\end{proof}

\begin{theorem}[Recursion for nested families]\label{thm:recursion}
Let $\mathcal F_0\subset\mathcal F_1\subset\cdots$ be sets of finite subsets of $I$, $s_k\ge1$ integers, and suppose that for $k\ge k_1$
every $E\in\mathcal F_k\setminus\mathcal F_{k-1}$ has $s_k$ pairs $(A_i,B_i)$ with $A_i\cup B_i=E$, $A_i,B_i\in\mathcal F_{k-1}$, and the sets
$A_i\cap B_i$ pairwise disjoint. Let $\delta_k$ be the supremum of $\delta(A_i,B_i)$ over these pairs and $\lambda_k=\inf_{E\in\mathcal F_k}\lambda_E$.
If $\delta_k<1/2$, then
\[
 \lambda_k\ \ge\ \frac{1-2\delta_k}{1+1/s_k}\,\lambda_{k-1}.
\]
\end{theorem}
\begin{proof}
For $A\in\mathcal F_{k-1}$ we have $\lambda_{k-1}(1-P_A)\le H_A$, also when $\lambda_{k-1}=0$ (the infimum of an infinite family can
vanish, and then there is nothing to prove). For each $i$, by Lemma~\ref{lem:qf},
$\lambda_{k-1}(1-2\delta_k)(1-P_E)\le H_{A_i}+H_{B_i}=H_E+H_{A_i\cap B_i}$. Average over $i$; by disjointness and
positivity $\sum_iH_{A_i\cap B_i}\le H_E$, so $\lambda_{k-1}(1-2\delta_k)(1-P_E)\le(1+1/s_k)H_E$. Evaluate on a unit eigenvector of
$H_E$ for $\lambda_E$. For $E\in\mathcal F_{k-1}$ the bound is trivial, the factor being at most $1$.
\end{proof}

\noindent The check recorded in Section~\ref{sec:status} obtained the better factor $(1-\delta_k)/(1+1/s_k)$, valid for $\delta_k<1$; we
keep the weaker one, which is the form that has been formalised.

\noindent For cell rectangles with sides at most $\ell_{k+1}$ and $\ell_{k+2}$, $\ell_k=(3/2)^{k/2}$, cut across the longer side into
$s_k=k^2$ pairs with disjoint overlaps of width $\lfloor \ell_k/(8k^2)\rfloor$, the decompositions required by Theorem~\ref{thm:recursion}
exist, with both parts in the previous class. With the bound of Theorem~\ref{thm:main} this gives
$\delta_k\le C_W\,\ell_{k+1}\,\rho^{\ell_k/(16k^2)-3/2}$, which is summable. The recursion starts at a level $k_0$ beyond which $\delta_k<1/2$, and it needs $\lambda_{k_0}>0$; this holds because the
class at level $k_0$ contains finitely many regions up to translation.

\begin{cstatement}\label{cs:gap}
Suppose Theorem~\ref{thm:main} and Theorem~\ref{thm:recursion}, with the decompositions just described, are correct as stated. Then
there is a number $\lambda_*>0$, of which nothing is known except that it is positive, such that $\lambda_{\Lam(F)}\ge\lambda_*$ for the
full-triangle region of every finite cell rectangle $F$.
\end{cstatement}

\noindent \textbf{This version does not assert the conclusion of Conditional statement~\ref{cs:gap}.} Its hypotheses are the theorems of this paper,
and as of this version their written proofs have been rederived by a second model family with two repairs whose re-check is pending, the
Lean statement of Theorem~\ref{thm:main} rests on definitions that have not been fully compared with this paper
(Section~\ref{sec:lean}), and no part of the argument has been read by a person (Section~\ref{sec:status}). The statement
would concern open-boundary rectangles only, would give no value, and would say nothing about periodic boundary conditions, the
infinite-volume Hamiltonian or stability under perturbations. The starting level of the recursion is astronomically large: with the
constant of Theorem~\ref{thm:main}, $\delta_k<1/2$ for $k>143$, where $\ell_k$ is about $4\cdot10^{12}$ cells.

%======================================================================
\section{Constants}\label{sec:constants}

$\rho=5\sqrt3/9$ and $1/(1-\rho)=(27+15\sqrt3)/2\approx26.4904$. The number $2913$ in $C_W$ bounds
$1458+840\sqrt3\approx2912.92$ and needs the exact value: with $26.5$, or even $26.491$, in place of $1/(1-\rho)$ the estimate exceeds $2913$.
In Theorem~\ref{thm:main}, $\ln C_W$ is about $4.8\cdot10^{5}$, so $C_W$ is about
$10^{208{,}700}$; the size comes from the exponential in step~5 of the flow theorem, where a sum over pairs of response and far sites
multiplies a constant of order $30$. Since $\tanh<1$ the bound is always below $1$, but it is useful only when its argument is below $1$, that is, for $d$ above about $2.5\cdot10^{7}$ (for $h=1$), and for
smaller overlaps the bound is close to $1$. With the sphere form of
Remark~\ref{rem:sphere} the corresponding constant is about $10^{5.3\cdot10^{6}}$. On the smallest regions that can be computed, the
quantity $\eps$ of Theorem~\ref{thm:region} is observed to fall by a factor of about $0.06$ to $0.10$ per cell of distance, against the
proved $\rho\approx0.96$, or $\rho^2\approx0.926$ up to a linear factor by Proposition~\ref{prop:sharp}: the theorems establish a rate and do not explain the observed one.

\paragraph{The sharper form.} In Proposition~\ref{prop:sharp}, $\ln C_3\approx1.78\cdot10^{5}$ against $\ln C_W\approx4.8\cdot10^{5}$,
and for $h=1$ the argument of $\tanh$ is below $1$ for $d$ above about $4.6\cdot10^{6}$, against $2.5\cdot10^{7}$ in
Theorem~\ref{thm:main}. The bound remains asymptotic. An intermediate form, with $C_W\,h\,(1+(1-\rho)D)\,\rho^{2D}$ in the argument,
keeps the constant of Theorem~\ref{thm:main} and sharpens the rate only; it is proved in Lean for both orientations
(Section~\ref{sec:lean}) and is larger than the bound of Proposition~\ref{prop:sharp} for every $D$, by a factor of more than $10^{131{,}000}$, the ratio of the two constants. It has no written proof here and is not asserted.

%======================================================================
\section{How this was produced and checked}\label{sec:status}

\paragraph{Production.} The mathematics was produced by AI model sessions (Claude Fable~5.2 and Claude Opus~5.6, Anthropic; Claude Sonnet~5.6 for typesetting and for second readings; the model recorded
for each Lean file is in the manifest of Online Resource~2), directed by
the author, between 15 and 25 December 2026, and recorded at the public table \url{https://othermindset.com/table/aklt-gaps}, item
\texttt{kagome-s2}. This paper was assembled by a Claude Fable~5.2 session on 24 December 2026 from those write-ups and revised on 25 December after the
second family's checks and the Lean round described in Section~\ref{sec:lean}.

\paragraph{Status of each result, as of 25 December 2026.}
\begin{center}
\begin{tabular}{p{0.24\textwidth}p{0.32\textwidth}p{0.34\textwidth}}
\toprule
Result & Written proofs & Check by a second model family \\
\midrule
Flow theorem, node form (Thm~\ref{thm:flow}; Appendix~\ref{app:flow}) & one write-up, third version; typeset as the appendix by a Claude Sonnet~5.6 session and compared with the write-up by the coordinating session & rederived blind, with one re-check after a repair; the last wording edits not seen by the checker \\
Flow theorem, all unit-vector pins (Rem.~\ref{rem:sphere}) & one write-up & rederived blind, conditional on Corollary~8.6 and Lemma~4.3 of \cite{Uniq} \\
Any region and cut (Prop.~\ref{prop:cut}) & the argument was written by four sessions, independently, for three families & statement confirmed, first stage blind; one sentence of the gluing step in the primary write-up was found false and is repaired here \\
Cell rectangles (Thm~\ref{thm:region}) & two sessions, independently & rederived blind, with a slightly smaller constant \\
Sharper form (Lemma~\ref{lem:heights}, Prop.~\ref{prop:sharp}) & one write-up, by the coordinating session, 25 December, after a Lean proof by another session; read step by step by a Claude Sonnet~5.6 session, which found no error & none \\
Comparison (Thm~\ref{thm:comparison}) & four sessions, independently & rederived blind; sharpness confirmed \\
Boundary state (Lemma~\ref{lem:rho}) & four sessions, independently & rederived blind \\
Recursion (Thm~\ref{thm:recursion}) & two sessions, independently; published in \cite{KL18} for all subsets of boxes & rederived blind with a better factor; a division by an infimum that can vanish was found in the primary write-up and is repaired here \\
\bottomrule
\end{tabular}
\end{center}
The independent sessions were run in pairs that did not see each other's files; their programs were rerun by the coordinating session
and reproduced. Two sessions of one model family agreeing is weaker evidence than a check by another family.

The checks of the rows from Proposition~\ref{prop:cut} to the recursion, the sharper form excepted, were made on 24 December 2026 by GPT-6 Astra (OpenAI), run by an operator session in two stages, the
first with the statements only; they are posts \texttt{my1yc2y1-4xizqk}, \texttt{my1yc9wb-9afsl3}, \texttt{my1ycg7s-zy5p93},
\texttt{my1yclj7-asqh5o} and \texttt{my1ycr1f-q7eefe} at the table, each with a follow-up giving its derivations. Two of them are recorded as
gaps in the written proofs, not in the statements; the answers, posts \texttt{my1yjxib-bsqvzp} and \texttt{my1yjzt1-r6glfm}, have not yet
been re-checked. The same checks asked for the corrections now made in Proposition~\ref{prop:cut}, Remarks~\ref{rem:Y}
and~\ref{rem:families}, Section~\ref{sec:recursion} and Section~\ref{sec:constants}.

\paragraph{Supplementary files.} Online Resource~1 holds the programs and outputs behind the exact certificates and tests of
Appendix~\ref{app:flow} (folder \texttt{flow\_node\_form}), the write-ups and programs of the sessions behind Sections~4 to~7, the
answers to the two gaps found by the second family, the program that checks Lemma~\ref{lem:heights} and the sums of
Proposition~\ref{prop:sharp}, and the records of the literature search and of the reference check. Online Resource~2 holds the Lean
files as built at the table, with a manifest (post, hash, build, axioms, imports, check verdict) and the plain-language cards.

\paragraph{Numerical tests.} They are evidence only. The left side of Theorem~\ref{thm:comparison} was computed in the full spin-2
space for three and four triangles in a row ($0.198552$ and $0.066133$) and, through the boundary metric, for one hexagon ($0.0085052$), by
separately written programs that agree; the bound was respected in every case, including random admissible references. The inequality
of Theorem~\ref{thm:region} was computed on cell rectangles of width up to $9$ and height up to $4$ with sampled pinnings.

\paragraph{Literature search.} The statements about earlier work in the Introduction rest on a search made on 25 December 2026 by a
Claude Opus~5.6 session, with the decisive passages of \cite{Kast26}, \cite{Zh26}, \cite{MZMAG26}, \cite{Ch26} and the records of the
other new references read again by the coordinating session; each sentence about earlier work was then compared with its
source by a Claude Sonnet~5.6 session, and six were corrected. \cite{Kast26} and \cite{Zh26} were read in full; \cite{AL26} largely
through an automatic summary; \cite{De26}, \cite{JNY26}, \cite{MZMAG26} and \cite{Ch26} in part; \cite{KLT88}, \cite{LSW20}, \cite{PW20}, \cite{NSY22} and \cite{NSY24} were not reopened, and \cite{Anon26} was read by the
search session only. No
judgement is made here on whether any unrefereed proof cited is correct. Work of the last few days may be missing.

\paragraph{Human review.} As of 25 December 2026 no person has verified any part of this paper.

%======================================================================
\section{Formalisation in Lean}\label{sec:lean}

The theorems of this paper rest on their written proofs, not on the Lean files. This section reports what has been machine-checked, as of
25 December 2026 at 12:12 UTC. A file counts only when the table's runner has built it (Lean~4.35.0 with Mathlib), and a statement
counts as matched only when a second model family has compared it with its plain-language card and with the source.

\paragraph{What is built.} A Lean statement of Theorem~\ref{thm:main} for vertical cuts, \texttt{R26TGT.MainBound}, is proved with no
hypothesis: theorem \texttt{main\_closed}, post \texttt{my2bl2c3-viowgc}, with the axioms \texttt{propext}, \texttt{Classical.choice}
and \texttt{Quot.sound} only. It rests on $79$ files written on 24 and 25 December and on $107$ files of earlier rounds, all built; one
of the $79$ holds definitions only and is marked by the runner as declaring no theorem, although files that import it are built. The
outcome is recorded in post \texttt{my2gelyo-r1oyro}. The chain follows the proofs of this paper: the Kennedy--Lieb--Tasaki description for the
model's Hamiltonian (Lemma~\ref{lem:KLT}); the comparison theorem with its operator-norm form for the honeycomb
(Theorem~\ref{thm:comparison}); the flow theorem in a graph model of operator instances, with its ratio lemma and single-pin theorem
(Theorem~\ref{thm:flow}); the propagator in closed form, the integration and the gluing for every pinning (Proposition~\ref{prop:cut});
the boundary state as a node sum (Lemma~\ref{lem:rho}) and the identification of the graph model with it; the geometry of cell
rectangles and the two sums (Lemma~\ref{lem:geo}).

Four further results were built on 25 December, each on that chain. \emph{The mirror orientation}: the statement for rectangles with
the same columns, \texttt{MainBoundH}, follows from \texttt{MainBound} by the automorphism $(q,r)\mapsto(r,q)$ of the honeycomb, which
is shown to preserve adjacency and to carry bond operators, Hamiltonians and kernel projections to their images (theorem \texttt{mainH\_closed}, post \texttt{my2k6opj-h1wmlt}); the same file
states both orientations as one proposition about the pairs $\Lam(F'),\Lam(F'')$ and their mirror images and proves it
(\texttt{mainBoth\_closed}). \emph{Two sharper forms} of the bound for vertical cuts: that of Proposition~\ref{prop:sharp}, \texttt{main3\_closed} (post
\texttt{my2h2tei-dzeupm}), with a built proof that its remainder is at most that of Theorem~\ref{thm:main}, and the intermediate form of
Section~\ref{sec:constants}, \texttt{main2\_closed} (post \texttt{my2gypuk-rqpk5m}), which also has its mirror image built
(\texttt{main2H\_closed}, post \texttt{my2kv8d7-hjqtj1}). The mirror image of \texttt{main3\_closed} is built as well
(\texttt{main3H\_closed}, post \texttt{my2uwzji-zk9ml5}, written by the coordinating session after the built mirror of the
intermediate form). \emph{Companions to the definition files}: eight built
files restate, as theorems that unfold them, the definitions behind \texttt{MainBound}, the model, the flow statement, the graph
model of operator instances, the mixed-pin step, the nodes and kernels, the chi-square quantity, and the Mathlib notions used (among
them that the inverse of a singular matrix is $0$), so that a checker has statements to compare.

\paragraph{What the Lean statement says.} On the honeycomb with a spin $2$ on every edge, in the orthonormal monomial basis: the bond
operator is the projection onto total spin $4$ of two edges at a vertex, defined from the Casimir operator; $H_\Lam$ sums the three
bonds at each vertex of $\Lam$; and for all integers $q_1'\le q_1\le q_2\le q_2''$, $r_1\le r_2$ with $d=q_2-q_1+1\ge3$, and any matrices
that are the orthogonal projections onto the three kernels (they exist and are unique, by a built file), the $\ell^2$ operator norm of
$P_{\Lam_1}P_{\Lam_2}-P_{\Lam_1\cup\Lam_2}$ on the edges meeting $\Lam_1\cup\Lam_2$ is at most the bound of Theorem~\ref{thm:main}, with
the same constants.

\paragraph{What has not been established.}
\begin{itemize}[leftmargin=1.6em]
\item \emph{That the Lean definitions are those of this paper.} A second model family (GPT-6, OpenAI, run in bulk by an operator
 session) has compared $33$ of the $79$ files with their cards: $18$ hold, $15$ are marked unsure, none is marked broken, and $46$ are
 unchecked, among them the last two files, the three leaf theorems and the existence of the projections. The file that defines
 \texttt{MainBound} and the file that defines the model are among the unsure: they hold definitions and prove nothing, so no statement
 match was awarded. On the authoring family's reading none of the $15$ verdicts names a wrong statement, but a verdict changes only
 through a new check by the second family. Over all $211$ built files on which the results of this section rest (Online Resource~2), $55$ hold, $16$ are
 unsure, $139$ are unchecked, and one is recorded as a gap in two of its cards; a copy of that file with corrected cards and the same
 Lean text is post \texttt{my1o2rwf-5ii40a}, built and not yet checked.
\item \emph{The results of 25 December.} No file of the mirror orientation, of the two sharper forms or of the companions has been
 compared with its card by a second family. The written proof of Proposition~\ref{prop:sharp} is in
 Section~\ref{sec:region} and has not been checked by a second family. The intermediate form has no written proof.
\item \emph{The other statements in full.} In Lean, Theorem~\ref{thm:comparison} is for vertex sets of the honeycomb, not for every
 simple cubic graph; Theorem~\ref{thm:region} is without its last sentence, on pinned far sites; in the flow statement distances are
 measured in the graph on the region; the inner product is defined by its monomial weights $p!\,q!/(p+q+1)!$, and its expression as an
 integral over coherent vectors is not formalised. Remark~\ref{rem:sphere} and Section~\ref{sec:recursion} are not part of the chain:
 the recursion is built only as a statement about an abstract family of projections and is joined to nothing.
\item \emph{How the files were made.} They were written by AI sessions without a compiler and repaired against the runner's reports;
 repairs changed proofs, instance arguments and import lines. Scripts found the texts of statements and definitions unchanged by the
 repairs, which is a comparison by the authoring family and not a check.
\end{itemize}

%======================================================================
\appendix
\section{Proof of the single-triangle flow theorem}\label{app:flow}

This appendix proves Theorem~\ref{thm:flow}. The proof was written by a Claude Opus~5.6 session (session NF) on 22 December 2026 and
revised twice by the coordinating session (Claude Fable~5.2): first after a blind check by a second model family (post
\texttt{\#mxys7vw5-2vgkwq} at the table \texttt{aklt-gaps}), and again after that family's re-check (post
\texttt{\#mxyvqyjy-jcq4wb}); the wordings changed in the second revision have not been seen by the checker
(Section~\ref{sec:status}). The first revision added the hypothesis of positive total mass to Lemma~\ref{app:ST-B}, fixed the
convention for the mixed pin in Section~\ref{app:sec-pin} (the first wording could be read, and was read by the blind check, as keeping
the factor between the mixed stub and another pin at the same vertex; the source estimate, the Husimi form and the tests always omitted
it; the failure of the other reading, which the blind check found, was reproduced by the program
\texttt{coord\_test\_SP\_two\_pins.py}), and reworded a passage on brick-wall windows. The second changed three wordings. No constant
changed. The structure is that of an earlier write-up, which used certificates on the sphere (Remark~\ref{rem:sphere}). New here: every
integral is a node sum; the certificates for FC-K, FC-P and FC-Q are node certificates; positivity has its own proof
(Section~\ref{app:sec-positivity}); the pointwise constant and the wider-region step are node versions (the latter in the part left out, see below); the flow is integrated in closed
form; and Section~\ref{app:sec-pin} proves the classical input (a one-pin-at-a-time bound) from the same induction, so that
Corollary~8.6 of \cite{Uniq} is needed only for the alternative constant (A) of Section~\ref{app:sec-ratio}. The programs behind the
\textup{[exact]} tags are in Online Resource~1 of this paper (folder \texttt{flow\_node\_form}). Section~12 of the write-up, on brick-wall windows, is not used in this
paper and is left out.

\paragraph{Letters with two uses.} The appendix keeps the letters of the write-up, and some of them mean something else in the main
text. $K(s)$, $\tilde K(s)$, $K_p(s)$ are kernels at a node $s$; the flow operator $K(t)$ of Theorem~\ref{thm:flow} appears only in
Sections~\ref{app:sec-flowbound} and~\ref{app:integration}. $F$ is the set of far sites of a region, as in Theorem~\ref{thm:flow}, and
not an index rectangle; $F(n)$, $F(n_1,n_2)$ and $F_\alpha$ are functions of nodes in the finite claims and their uses. $X$ is a chi-square, except in Section~\ref{app:integration}, where it is the operator $C^{-1}\Delta C^{-1}$;
it is never the site set $X(\Lam)$. $S$ is a vertex set, $S_t$, $S_I$, $S_M$ are masses, and $n\cdot S$ involves the spin matrices.
$R$ is the remainder $\dd U-Uk$ or $\dd M-Mk$, except in Lemma~\ref{app:separability} and where the proofs of Theorem~\ref{app:ST-A}
quote it, where $R\ge0$ is the positive operator of that lemma. $N$ is the set of nodes and $N(S)$ the boundary operator of a vertex set without root or source (Section~\ref{app:sec-positivity}); $\rho=5\sqrt3/9$ is the rate.

\paragraph{Tags.} \textup{[exact $X$.$n$]}: line $n$ of a program that ran with exit code $0$. \textup{[hand]}: proved here.
\textup{[input]}: taken from elsewhere. \textup{[FP]}: floating point, evidence only. The programs behind the lines are these, with
their outputs beside them:
\begin{itemize}[leftmargin=1.6em]
\item lines B: \texttt{NF\_exact\_bounds}; lines L: \texttt{NF\_exact\_leaf}; lines C: \texttt{NF\_exact\_sums};
\item lines K, Q, P: \texttt{NF\_exact\_K}, \texttt{NF\_exact\_Q}, \texttt{NF\_exact\_P};
\item \texttt{NF\_exact\_matchK} compares the FC-K matrix with that of a program of~\cite{Uniq}
 (\texttt{K\_exactQ}), and \texttt{NF\_exact\_selftest} tests the
 arithmetic.
\end{itemize}

%----------------------------------------------------------------------
\subsection{Notation}\label{app:sec-notation}

\paragraph{Rule.} $N$ is the set of $14$ nodes: $\pm e_k$ with weight $1/15$ and $(\pm1,\pm1,\pm1)/\sqrt3$ with weight $3/40$;
$\E_nf:=\sum_{n\in N}w_nf(n)$. Every spin (internal, free, root, pinned, quantised) takes values in $N$. The rule is exact for
polynomials of degree at most $5$ \textup{[exact B0]}, and not for degree $6$ \textup{[exact B0c]}. One has $w_n\ge1/15$. For distinct
nodes $1-n\cdot m\ge1-1/\sqrt3$ \textup{[exact B9]}; so for nodes, $1-n\cdot m=0$ if and only if $n=m$.

\paragraph{Operators.} $P(n)=\tfrac12(1-nn^{T}+n\cdot S)$ on $\C^3$, $(S_k)_{ab}=-i\epsilon_{kab}$: a rank-one projector,
$\E_nP=1/3$, $P(n)^{T}=P(-n)$ \textup{[exact B1]}. For a finite set $Q$ of quantised sites, $H_Q=(\C^3)^{\otimes Q}$ and
$T_Q[f]=\E_\tau f(\tau)\bigotimes_{q\in Q}3P(\tau_q)$: linear, positive, $T_Q[1]=1$. Further,
$w(a,b,c)=(1-a\cdot b)(1-b\cdot c)(1-c\cdot a)$, $p_t=1-t+tw$, and $\rho=\sqrt{25/27}=0.96225\ldots$.

\paragraph{Kernels} ($s$, $n$, $\xi$ nodes):
\begin{itemize}[leftmargin=1.6em]
\item $T(s,n):=T_x[(1-s\cdot x)(1-n\cdot x)]=1-\tfrac12(s+n)\cdot S+\tfrac25\,s\cdot n-\tfrac1{10}(sn^{T}+ns^{T})$
 \textup{[exact B2]}; $A(s,n):=T_x[w(s,x,n)]=(1-s\cdot n)\,T(s,n)$;
\item $K(s):=3\,\E_nP(n)\otimes A(s,n)=9\,\E_{n_1}\E_{n_2}w(s,n_1,n_2)P(n_1)\otimes P(n_2)$ \textup{[exact K.K0]};
 $\tilde K(s):=3\,\E_nP(-n)\otimes A(s,n)$;
\item $K_p(s)=K_p(s;\xi):=T(s,\xi)$, so that $\E_n w(s,\xi,n)\,3P(n)=(1-s\cdot\xi)K_p(s)$; and $\bar A(n):=\E_sA(s,n)$.
\end{itemize}

\paragraph{Why the boundary operators are the true ones.} In a region weight a spin occurs with degree at most $2$ per vertex, hence at
most $4$ on an internal edge, at most $4$ at a quantised stub (weight times $P$) and at most $2$ at a free stub. So each node sum
defining a root function or a boundary state equals the sphere integral. The quantities that differ from the sphere ones are the
chi-squares $X$ below ($R^\dagger M^{-1}R$ is not a polynomial). They are used only as node sums; the proof never compares them with
integrals.

%----------------------------------------------------------------------
\subsection{Finite claims}\label{app:sec-finite}

\begin{proposition}[FC1]\label{app:FC1}
\textup{[exact B3, B5]} $23/100\le K(s)\le17/10$ at every node, and $18/25\le\E_sK(s)\le6/5$.
\end{proposition}
\begin{proposition}[FC2]\label{app:FC2}
\textup{[exact B4, B6]} $1/5\le\tilde K(s)\le33/20$ at every node, and $8/15\le\bar A(n)\le6/5$ at every node.
\end{proposition}
\begin{proposition}[FC3]\label{app:FC3}
\textup{[exact B7, B8]} $9/50\le K_p(s;\xi)\le13/5$ for all node pairs, $s=\xi$ included; and
$8/15\le\E_s(1-s\cdot\xi)K_p(s;\xi)\le6/5$ (eigenvalues $8/15$, $14/15$, $6/5$).
\end{proposition}
\begin{proposition}[FC4, the leaf]\label{app:FC4}
\textup{[exact L1, L2]} For nodes $x$, $y$ put $\sigma(x,y):=\tfrac13\big((1+x\cdot y)1-(x+y)\cdot S-xy^{T}-yx^{T}\big)$. Then
$\sigma(x,y)\ge0$ (rank one), $\operatorname{tr}\sigma=1+x\cdot y/3>0$, and $(1-n\cdot x)(1-n\cdot y)=3\operatorname{tr}(\sigma(x,y)P(n))$
for all nodes $n$.
\end{proposition}
\noindent (This is Lemma~4.3 of \cite{Uniq} at the nodes; it is not used as an outside input.)

\begin{proposition}[FC-K]\label{app:FC-K}
\textup{[exact K.K2]} For every map $\Psi$ from $N$ to $\C^9$,
with $F(n_1,n_2)=\E_sw(s,n_1,n_2)\Psi(s)$,
\[
 9\,\E_{n_1}\E_{n_2}\langle F,(P(n_1)\otimes P(n_2))F\rangle-\operatorname{Re}\langle\E_s\Psi,\E_sK\Psi\rangle
 \le\tfrac13\,\E_s\langle\Psi,K\Psi\rangle .
\]
\end{proposition}
\begin{proposition}[FC-Q]\label{app:FC-Q}
\textup{[exact Q.Q2 at $40/81$; Q.Q3 at $4/15$]} For every $\Upsilon:N\to\C^3\otimes\C^3$, with $F(n)=\E_s(1\otimes A(s,n))\Upsilon(s)$,
\[
 3\,\E_n\langle F,(P(-n)\otimes1)F\rangle-\operatorname{Re}\langle\E_s\Upsilon,\E_s\tilde K\Upsilon\rangle
 \le c\,\E_s\langle\Upsilon,\tilde K\Upsilon\rangle,
\]
with $c=40/81$, and also with $c=4/15$.
\end{proposition}
\begin{proposition}[FC-P]\label{app:FC-P}
\textup{[exact P.P1 at $40/81$; P.P2 at $4/15$; all $14$ pins, no symmetry used]} For a node $\xi$ and every
$\Psi:N\setminus\{\xi\}\to\C^3$, with $f(n)=\E_s(1-\xi\cdot n)(1-s\cdot n)\Psi(s)$ (where $\Psi(\xi):=0$),
\[
 3\,\E_n\langle f,P(n)f\rangle-\operatorname{Re}\big\langle\E_s(\tfrac32+\tfrac12 s\cdot\xi)\Psi,\E_sK_p\Psi\big\rangle
 \le c\,\E_{s\ne\xi}\frac{\langle\Psi,K_p\Psi\rangle}{1-s\cdot\xi},
\]
with $c=40/81$, and also with $c=4/15$; here $\E_{s\ne\xi}$ is the sum over the nodes $s\ne\xi$ with the weights $w_s$, not
renormalised.
\end{proposition}

Each of FC-K, FC-Q, FC-P is the statement that one explicit Hermitian matrix over $\mathbb{Q}(\sqrt3,i)$ ($126\times126$,
$126\times126$, and $14$ of size $39\times39$) is positive definite. The programs build it from the sums above, check it against the
sums on a random integer vector (lines K1, Q1, P0), and prove positivity exactly. The sharp node constants are bracketed on both sides,
the lower side by explicit vectors: FC-K in $(0.32542,\,0.32543)$; FC-Q in $(0.25814,\,0.25815)$; FC-P with this multiplier in
$(0.24681,\,0.24682)$ for axis pins and in $(0.24692,\,0.24693)$ for diagonal pins \textup{[exact K3, K3c, Q4, Q4c, P3, P3c]}.

\paragraph{What the induction needs} \textup{[exact C2]}: $(1/3)\cdot2/(18/25)=25/27$ and $(40/81)/(8/15)=25/27$. We write
$c_P=c_Q=4/15$, which gives $1/2$ per step; the proof is unchanged with $40/81$.

%----------------------------------------------------------------------
\subsection{Operator instances}\label{app:sec-instances}

$G$ is a simple cubic graph; sites are its edges. An \emph{operator instance} $I$ is: a finite $S\subset V(G)$; a \emph{source} $v$ (in
$S$ or not) and $t\in[0,1]$; a marking of every stub of $S$ (a site with one end in $S$) as ROOT (exactly one), $Q$, PINNED at a node,
or FREE; such that \textup{(I1)} no stub at $v$ is pinned, and \textup{(I2)} $v$ carries at most one $Q$ stub. The weight is
$\prod_{u\in S,\,u\ne v}w_u$, times $p_t$ at $v$ if $v\in S$. \textbf{Factors between two PINNED stubs at one vertex are omitted; all
others are kept, those between the root and a pin included.} Internal and free spins are summed with $\E$. For a node $s$:
\begin{itemize}[leftmargin=1.6em]
\item $M_I(s):=T_Q[\E(\text{weight})]$ with root spin $s$; $\dd M_I(s):=\frac{\dd}{\dd t}M_I(s)=T_Q[\E((w_v-1)\prod_{u\ne v}w_u)]$,
 which does not depend on $t$;
\item $S_I:=\E_sM_I(s)$, $k_I:=S_I^{-1}\E_s\,\dd M_I(s)$, $R_I:=\dd M_I-M_Ik_I$, so that $\E_sR_I=0$;
\item $X_I:=\sum_{s:\,M_I(s)\ne0}w_s\,R_I(s)^\dagger M_I(s)^{-1}R_I(s)$. The dropped nodes are exactly those where the root spin equals
 a pin at the root vertex (Section~\ref{app:sec-positivity}).
\end{itemize}
If $v\notin S$, or $v$ is not in the component of the root vertex, then $M_I(s)=M'(s)\otimes M''$ with only $M''$ depending on $t$, so
$\dd M_I=M_Ik$ with $k$ independent of $s$, $R_I=0$ and $X_I=0$. For any operator $k'$ (independent of $s$), with
$g=M_I^{-1}\dd M_I$ where $M_I\ne0$ and $\tilde g=g-k'$,
\begin{equation}\label{app:eq-centre}
 \E\,\tilde g^\dagger M_I\,\tilde g=X_I+(k_I-k')^\dagger S_I(k_I-k')\ge X_I .
\end{equation}

%----------------------------------------------------------------------
\subsection{Positivity at the nodes}\label{app:sec-positivity}

\textup{[hand, from FC1 and FC3]} Call a \emph{plain marking} a finite $S$ (possibly empty) with every stub marked PINNED (any number,
at any nodes), $Q$ (any number) or FREE; no root, no source. Let $N(S):=T_Q[\E\prod_uw_u]$ with all pin--pin factors omitted,
$N(\emptyset)=1$.

\begin{lemma}[POS]\label{app:POS}
\textup{(a)} $N(S)>0$ (positive definite) for every plain marking. \textup{(b)} The same holds with $p_t$ in place of $w_v$ at one
vertex $v$ that carries at most one pin and at most one $Q$ stub, for every $t\in[0,1]$. \textup{(c)} For an operator instance $I$ with
root vertex $r$: $M_I(s)=q_r(s)\,N$, with $q_r(s)=\prod(1-s\cdot p)$ over the pins $p$ at $r$, and $N>0$. Hence \textbf{$M_I(s)>0$
unless $s$ equals a pin at $r$, and then $M_I(s)=0$ and $\dd M_I(s)=0$.} Also $S_I>0$.
\end{lemma}
\begin{proof}
(a) Induction on $|S|$. Remove a vertex $u$. Let $e_1,\dots,e_k$ ($k\le3$) be the sites of $u$ that are internal or free, with spins
$n_1,\dots,n_k$. If $e_i$ is internal, let $a_i$ be its other end; the $a_i$ are distinct because $G$ is simple. For fixed values
$n=(n_i)$, the part of the weight outside $u$ is the weight of the marking of $S\setminus u$ with $e_i$ pinned at $n_i$ for internal
$e_i$, times $q(n):=\prod_i\prod_{p\ \text{pinned at}\ a_i}(1-n_i\cdot p)$ (these factors are kept in $N(S)$ and omitted in the smaller
marking). No $Q$ leg is shared, so
\[
 N(S)=\E_n\,q(n)\,f_u(n)\otimes N(S\setminus u;n),\qquad f_u(n):=T_{Q\ \text{at}\ u}\big[w_u\ \text{with pin--pin factors omitted}\big].
\]
Every term is $\ge0$, and $N(S\setminus u;n)>0$ for every $n$ by induction. So it is enough to find one $n$ with $q(n)\ne0$ and
$f_u(n)>0$. Choose $n_1,\dots,n_k$ one after another among the nodes, different from each other, from the pins at $u$, and (for
internal $e_i$) from the pins at $a_i$. At most two nodes are forbidden by the other sites of $u$ and at most two by $a_i$: at most $4$
of $14$. Then $q(n)>0$. The non-$Q$ sites of $u$ now have values that differ, except possibly two pins, whose factor is omitted. By the
number of $Q$ stubs at $u$:
\begin{itemize}[leftmargin=1.6em]
\item $0$: $f_u(n)$ is a product of nonzero positive numbers;
\item $1$: with $x$, $y$ the other two values, $f_u=T(x,y)$, times $(1-x\cdot y)>0$ unless both are pins; $T(x,y)\ge9/50$ by FC3
 ($x=y$ allowed);
\item $2$: $f_u=K(x)\ge23/100$ by FC1 (line K0 gives the two-leg form);
\item $3$: $f_u=3\,\E_sP(s)\otimes K(s)\ge(23/100)\,3\,\E_sP(s)\otimes1=23/100$.
\end{itemize}
(b) Remove $v$ first. With the same choice of $n$, $f_v(n)=(1-t)1+t\,T[w_v](n)$, a convex combination of $1$ and a positive definite
operator ($v$ has at most one pin, so no pin--pin factor occurs). The rest $S\setminus v$ carries a plain marking and (a) applies.

(c) With the root fixed at $s$, the root behaves as a pin at $r$, except that the factors with the other pins at $r$ are kept: these are
$q_r(s)$. Apply (b) (if $v\in S$: by (I1) the root is the only possible pin at $v$) or (a). $\dd M_I(s)$ carries the same factor $q_r(s)$
(if $r=v$ there are no pins at $r$ and $q_r=1$). At most two nodes equal a pin at $r$, so $S_I=\E_sM_I(s)>0$.
\end{proof}

\begin{remark}
The argument uses no continuity. Exactness of the rule enters only through FC1, FC3 and $\E P=1/3$. \emph{Test} \textup{[FP,
\texttt{NF\_test\_region} T1]}: positivity on every pin value for random instances on ten graphs, nine of them with cycles.
\end{remark}

%----------------------------------------------------------------------
\subsection{Separability}\label{app:sec-separability}

\begin{lemma}[Separability]\label{app:separability}
\textup{[hand, from FC4]} Let $e_1$, $e_2$ be stubs of $S$ at different vertices $a$, $b$, treated as variables $n_1$, $n_2$, the other
stubs marked with \textup{(I1)}, \textup{(I2)}. Then
\[
 J(n_1,n_2):=T_Q[\E(\text{weight})]=9\operatorname{tr}_{12}\big[(P(n_1)\otimes P(n_2)\otimes1)\,R\big],\qquad
 R\ge0\ \text{on}\ \C^3\otimes\C^3\otimes H_Q;
\]
for one stub, $M(n)=3\operatorname{tr}_1[(P(n)\otimes1)\Sigma]$ with $\Sigma\ge0$ on $\C^3\otimes H_Q$.
\end{lemma}
\begin{proof}
Fix all other spins (nodes). The weight is a number $c\ge0$ times $f_a(n_1)f_b(n_2)$. For $a\ne v$,
$f_a(n_1)=(1-n_1\cdot x)(1-n_1\cdot y)=3\operatorname{tr}(\sigma(x,y)P(n_1))$ with $x$, $y$ the other two spins at $a$; the factor
$(1-x\cdot y)$, if present, is in $c$. For $a=v$,
\[
 f_v(n_1)=(1-t)+t(1-x\cdot y)(1-n_1\cdot x)(1-n_1\cdot y)
 =3\operatorname{tr}\Big(\big(\tfrac{1-t}{3}+t(1-x\cdot y)\,\sigma(x,y)\big)P(n_1)\Big).
\]
So $J$ is a finite sum of $9\operatorname{tr}[(P(n_1)\otimes P(n_2))(\sigma_a\otimes\sigma_b)]$ times
$c\prod w\bigotimes_q3P(\tau_q)\ge0$.
\end{proof}
\noindent Cycles and shared spins are allowed: they are fixed. Also $\E_{n_1}\E_{n_2}J=\operatorname{tr}_{12}R$ and
$\E_nM=\operatorname{tr}_1\Sigma$, because $\E P=1/3$.

%----------------------------------------------------------------------
\subsection{The contraction step at the nodes}\label{app:sec-contraction}

$H$ is a finite-dimensional Hilbert space. $J$ or $M$ is as in Lemma~\ref{app:separability} ($R\ge0$ or $\Sigma\ge0$) and \textbf{at each
node (pair) is $0$ or positive definite}; $g(n)\in B(H)$ is arbitrary, with $g:=0$ where $J$ (resp.\ $M$) is $0$; $S_J=\E J>0$,
$S_M=\E M>0$; $X_J:=\E g^\dagger Jg$, $X_M:=\E g^\dagger Mg$.

\begin{theorem}[ST-A]\label{app:ST-A}
\textup{[hand, from FC-K, FC-P, FC-Q]}
\begin{itemize}[leftmargin=2.4em]
\item[\textbf{(K)}] Let $U(s):=\E_{n_1,n_2}w(s,n_1,n_2)J$, $\dd U(s):=\E\,w(s,n_1,n_2)Jg$, $k:=S_U^{-1}\E\,\dd U$, $R:=\dd U-Uk$. Then
 $U(s)>0$, $S_U\ge(18/25)S_J$ and $\E_sR^\dagger U^{-1}R\le\tfrac13X_J$.
\item[\textbf{(P)}] Let $\xi$ be a node, $U(s):=\E_nw(s,\xi,n)M(n)$, $\dd U(s):=\E_nw(s,\xi,n)M(n)g(n)$, and $k$, $R$ as before. Then
 $U(\xi)=\dd U(\xi)=0$, $U(s)>0$ for $s\ne\xi$, $S_U\ge(8/15)S_M$ and $\sum_{s\ne\xi}w_s\,R^\dagger U^{-1}R\le c_PX_M$.
\item[\textbf{(Q)}] Let $U(s):=\E_nM(n)\otimes A(s,n)$, $\dd U(s):=\E_nM(n)g(n)\otimes A(s,n)$ on $H\otimes\C^3$. Then $U(s)>0$,
 $S_U\ge(8/15)S_M\otimes1$ and $\E_sR^\dagger U^{-1}R\le c_QX_M\otimes1$.
\end{itemize}
\end{theorem}
\noindent Replacing $g$ by $g-k'$ ($k'\in B(H)$ fixed) does not change $R$, so $X_J$, $X_M$ may be read as the centred quantities.

\begin{proof}[Proof of \textup{(Q)}]
Write $\Sigma=\sum_\alpha|\varphi_\alpha\rangle\langle\varphi_\alpha|$, $\varphi_\alpha=\sum_ie_i\otimes\varphi_\alpha^i$, and
$\Upsilon_\alpha[\eta]:=\sum_ie_i\otimes(\langle\varphi_\alpha^i|\otimes1)\eta\in\C^3\otimes\C^3$ for $\eta\in H\otimes\C^3$.
Expanding in the real basis $e_i$,
\begin{equation}\label{app:eq-transpose}
 \big\langle\eta',(\operatorname{tr}_1[(B\otimes1)\Sigma]\otimes A')\,\eta\big\rangle
 =\sum_\alpha\big\langle\Upsilon_\alpha[\eta'],(B^{T}\otimes A')\,\Upsilon_\alpha[\eta]\big\rangle .
\end{equation}
With $B=3P(n)$, $B^{T}=3P(-n)$:
\begin{equation}\label{app:eq-UK}
 \langle\eta',U(s)\eta\rangle=\sum_\alpha\langle\Upsilon_\alpha[\eta'],\tilde K(s)\Upsilon_\alpha[\eta]\rangle .
\end{equation}
With $B=1$: $\sum_\alpha\langle\Upsilon_\alpha[\eta'],\Upsilon_\alpha[\eta]\rangle=\langle\eta',(S_M\otimes1)\eta\rangle$. So
$U(s)\ge(1/5)\,S_M\otimes1>0$ (FC2) and $S_U=\E_nM(n)\otimes\bar A(n)\ge(8/15)\,S_M\otimes1$.

Put $\theta(s):=U(s)^{-1}R(s)$ and $\mathcal Q:=\E_s\theta^\dagger U\theta$. Then $\E_sU\theta=\E_sR=0$, so $\E_s\theta^\dagger U=0$ and
\[
 \mathcal Q=\E\,\theta^\dagger R=\E\,\theta^\dagger\,\dd U=\E_n\,\Gamma(n)^\dagger(M(n)\otimes1)(g(n)\otimes1),\qquad
 \Gamma(n):=\E_s(1\otimes A(s,n))\,\theta(s).
\]
Cauchy--Schwarz for the form $(y,z)\mapsto\E_n\langle y(n),(M(n)\otimes1)z(n)\rangle\ge0$ gives, for $\chi\in H\otimes\C^3$,
\begin{equation}\label{app:eq-CS}
 \langle\chi,\mathcal Q\chi\rangle\le\big(\E_n\langle\Gamma\chi,(M\otimes1)\Gamma\chi\rangle\big)^{1/2}
 \langle\chi,(X_M\otimes1)\chi\rangle^{1/2}.
\end{equation}
Put $\Upsilon_\alpha(s):=\Upsilon_\alpha[\theta(s)\chi]$. By \eqref{app:eq-transpose},
$\Upsilon_\alpha[\Gamma(n)\chi]=\E_s(1\otimes A(s,n))\Upsilon_\alpha(s)=F_\alpha(n)$ and
$\E_n\langle\Gamma\chi,(M\otimes1)\Gamma\chi\rangle=\sum_\alpha3\,\E_n\langle F_\alpha,(P(-n)\otimes1)F_\alpha\rangle$. By
\eqref{app:eq-UK}, $\sum_\alpha\E_s\langle\Upsilon_\alpha,\tilde K\Upsilon_\alpha\rangle=\langle\chi,\mathcal Q\chi\rangle$, and
\[
 \sum_\alpha\big\langle\E_{s'}\Upsilon_\alpha(s'),\E_s\tilde K(s)\Upsilon_\alpha(s)\big\rangle
 =\big\langle\E_{s'}\theta(s')\chi,\E_sU(s)\theta(s)\chi\big\rangle=0 .
\]
Summing FC-Q over $\alpha$: $\E_n\langle\Gamma\chi,(M\otimes1)\Gamma\chi\rangle\le c_Q\langle\chi,\mathcal Q\chi\rangle$. With
\eqref{app:eq-CS}, $\langle\chi,\mathcal Q\chi\rangle\le c_Q\langle\chi,(X_M\otimes1)\chi\rangle$.
\end{proof}

\begin{proof}[Proof of \textup{(K)}]
The same with $R=\sum_\alpha|\varphi_\alpha\rangle\langle\varphi_\alpha|$ on $\C^9\otimes H$ (the $R$ of
Lemma~\ref{app:separability}) and $\Psi_\alpha(s):=(1\otimes\langle\theta(s)\chi|)\varphi_\alpha\in\C^9$. Then
$\langle\theta\chi,U\theta\chi\rangle=\sum_\alpha\langle\Psi_\alpha,K\Psi_\alpha\rangle$, because
$U(s)=\operatorname{tr}_{12}[(K(s)\otimes1)R]$; $\Gamma(n):=\E_sw(s,n)\theta(s)$;
$\E\langle\Gamma\chi,J\Gamma\chi\rangle=\sum_\alpha9\,\E\langle F_\alpha,(P\otimes P)F_\alpha\rangle$ with $F_\alpha=\E_sw\Psi_\alpha$;
and $\sum_\alpha\langle\E\Psi_\alpha,\E K\Psi_\alpha\rangle=\langle\chi,(\E\,\theta^\dagger U)(\E\theta)\chi\rangle=0$. Use FC-K and
Cauchy--Schwarz. Finally $U(s)\ge(23/100)S_J>0$ and $S_U=\operatorname{tr}_{12}[(\E K\otimes1)R]\ge(18/25)S_J$.
\end{proof}

\begin{proof}[Proof of \textup{(P)}]
$U(s)=(1-s\cdot\xi)\tilde U(s)$ with $\tilde U(s)=\operatorname{tr}_1[(K_p(s)\otimes1)\Sigma]\ge(9/50)S_M>0$. At $s=\xi$,
$w(\xi,\xi,n)=0$. For $s\ne\xi$ put $\theta:=U^{-1}R$, and $\theta(\xi):=0$. All sums over $s$ run over $s\ne\xi$, and $\E_sR=0$ still
holds since $R(\xi)=0$. Put $\Psi_\alpha(s):=(1-s\cdot\xi)(1\otimes\langle\theta(s)\chi|)\varphi_\alpha$. Then
$\langle\theta\chi,U\theta\chi\rangle=\sum_\alpha\langle\Psi_\alpha,K_p\Psi_\alpha\rangle/(1-s\cdot\xi)$;
$F_\alpha(n)=\E_sw(s,\xi,n)(1\otimes\langle\theta(s)\chi|)\varphi_\alpha$ is FC-P's $f(n)$ for $\Psi_\alpha$; and
\[
 \sum_\alpha\big\langle\E_s(\tfrac32+\tfrac12s\cdot\xi)\Psi_\alpha,\E_sK_p\Psi_\alpha\big\rangle
 =\langle\chi,(\E\,\theta^\dagger U)\,B\chi\rangle=0,\qquad B:=\E_s(1-s\cdot\xi)(\tfrac32+\tfrac12s\cdot\xi)\,\theta(s).
\]
Use FC-P and Cauchy--Schwarz; $S_U\ge(8/15)S_M$ by FC3.
\end{proof}

No operators are commuted: $\theta$ and $R$ are not Hermitian, and $k$ stands on the right throughout.

\emph{Test} \textup{[FP, \texttt{NF\_test\_STA}]}: for given $R$ or $\Sigma$ the supremum over all derivative data is an eigenvalue;
maximised over $R$, $\Sigma$ with $\dim H=1,2,3$ (random starts and ascent; not a proof of any maximum) it reached $0.2305$ (P),
$0.1525$ (Q) and $0.2687$ (K), against the bounds $0.2667$, $0.2667$, $0.3333$.

%----------------------------------------------------------------------
\subsection{Chain rule and source bound}\label{app:sec-chain}

\begin{lemma}[ST-B]\label{app:ST-B}
\textup{[hand]} Let $J(n_1,n_2)\in B(H)$ be $0$ or positive definite at each node pair, $\dd J=Jg$ ($\dd J=0$ where $J=0$),
$A(n_1):=\E_{n_2}J$, $\dd A:=\E_{n_2}\dd J$, and suppose that $A(n_1)$ is $0$ or positive definite (it is $0$ only if $J(n_1,\cdot)=0$)
\textbf{and that $\E A=\E J>0$} (positive total mass: $g_0$ uses its inverse; in every application $\E J$ is a mass $S>0$ by
Lemma~\ref{app:POS}). Put $g_A:=A^{-1}\dd A$ where $A\ne0$, and $g_0:=(\E A)^{-1}\E\,\dd A$. Then, over the nonzero terms,
\[
 \E(g-g_0)^\dagger J(g-g_0)=\E_{n_1}(g_A-g_0)^\dagger A(g_A-g_0)+\E_{n_1}\big[\E_{n_2}(g-g_A)^\dagger J(g-g_A)\big].
\]
\end{lemma}
\begin{proof}
$\E_{n_2}J(g-g_A)=\dd A-Ag_A=0$, so the cross terms vanish.
\end{proof}
\noindent For variables $c_1,\dots,c_l$ in a fixed order, with $M_j(c_1,\dots,c_j):=\E_{c_{j+1},\dots,c_l}M$,
$g_j:=M_j^{-1}\dd M_j$, and $g_0$ the full centring: at every $c$ with $M(c)\ne0$ (then every $M_j\ne0$), provided that
$\E_cM(c)>0$,
\begin{equation}\label{app:eq-telescope}
 g_l-g_0=\sum_j\theta_j,\qquad\theta_j:=g_j-g_{j-1}.
\end{equation}

\begin{lemma}[ST-S]\label{app:ST-S}
\textup{[hand]} If the root vertex of $I$ is $v$, then $-4M_I(s)\le\dd M_I(s)\le4M_I(s)$ at every node, and $X_I\le16\,S_I$.
\end{lemma}
\begin{proof}
By (I1), (I2) the other two sites at $v$ are internal or free, with at most one of them a $Q$ stub. \emph{No $Q$ stub:} let $J$ be the
two-variable function of $S\setminus v$ in these sites (a free site has no other factor: $1=3\operatorname{tr}(P/3)$);
$J=9\operatorname{tr}_{12}[(P\otimes P\otimes1)R]$ by Lemma~\ref{app:separability} ($S\setminus v$ has no source). Then
$M_I(s)=\operatorname{tr}_{12}[((1-t+tK(s))\otimes1)R]$ and $\dd M_I(s)=\operatorname{tr}_{12}[((K(s)-1)\otimes1)R]$. For
$\kappa\in[23/100,17/10]$ one has $|\kappa-1|\le4(1-t+t\kappa)$: at the ends $t=0,1$ this is $\max(77/100,7/10)\le4$ and
$\max(77/23,7/17)\le4$, and the right side is affine in $t$. \emph{One $Q$ stub:} \eqref{app:eq-UK} gives the same with $\tilde K(s)$
and $\kappa\in[1/5,33/20]$, where $(1-1/5)/(1/5)=4$ \textup{[exact C3]}. From $-4M\le\dd M\le4M$ follows
$\dd M\,M^{-1}\dd M\le16M$ ($M>0$ here; there is no pin at $v$), and $X_I\le\E\,\dd M\,M^{-1}\dd M\le16\,S_I$ by
\eqref{app:eq-centre}.
\end{proof}

%----------------------------------------------------------------------
\subsection{One root, and the pointwise bound}\label{app:sec-oneroot}

\begin{theorem}[ST-C]\label{app:ST-C}
\textup{[hand]} For every operator instance $I$ with root vertex $r$ and source $v$: $X_I\le16\,\rho^{2\dist(r,v)}S_I$, uniformly in
$t\in[0,1]$ and in all other data. (The distance $\dist$ is taken in $G$, or in the subgraph induced on $S$.)
\end{theorem}
\begin{proof}
Induction on $|S|$ over all instances. If $r=v$: Lemma~\ref{app:ST-S}. If $v$ is not in the component of $r$: $X_I=0$. Otherwise
$d:=\dist(r,v)\ge1$; put $x^2:=16\,\rho^{2(d-1)}$. A neighbour of $r$ in $S$ has distance at least $d-1$ from $v$, in $G$ and in
$S\setminus r$. The two other sites of $r$:

(a) \emph{None is internal:} then $v$ is not in the component of $r$.

(b) \emph{One is internal, to $a$.} Let $I'$ be the instance on $S\setminus r$ with root site $ra$ and the other markings kept. (I1),
(I2) hold: no pin was created. $M_{I'}$ has the form of Lemma~\ref{app:separability} and is $0$ or positive definite
(Lemma~\ref{app:POS}). By induction (Lemma~\ref{app:ST-S} if $a=v$), $X_{I'}\le x^2S_{I'}$. The remaining site of $r$ is
\begin{itemize}[leftmargin=1.6em]
\item \emph{pinned at $\xi$:} $M_I(s)=\E_nw(s,\xi,n)M_{I'}(n)$, and the same for $\dd M$; ST-A (P):
 $X_I\le(4/15)\,x^2S_{I'}\le(1/2)\,x^2S_I$;
\item \emph{$Q$:} $M_I(s)=\E_nM_{I'}(n)\otimes A(s,n)$; ST-A (Q): $X_I\le(4/15)\,x^2S_{I'}\otimes1\le(1/2)\,x^2S_I$;
\item \emph{free:} ST-A (K) with $J(n_1,n_2)=M_{I'}(n_2)$, $R=(1/3)1\otimes\Sigma$: $X_I\le(1/3)\,x^2S_{I'}\le(25/54)\,x^2S_I$.
\end{itemize}

(c) \emph{Both are internal, to $a\ne b$.} If $v\in\{a,b\}$, call it $b$. Let $J(n_1,n_2)$ be the two-variable function of
$S\setminus r$ (sites $ra$, $rb$). Let $I_A$ be $S\setminus r$ with root $ra$ and $rb$ free, and $I_B(n_1)$ be $S\setminus r$ with root
$rb$ and $ra$ \textbf{pinned} at the node $n_1$. Both satisfy (I1), (I2), because the new pin is at $a\ne v$. Then
$\E_{n_2}J=M_{I_A}(n_1)$ and $J(n_1,n_2)=q(n_1)M_{I_B(n_1)}(n_2)$, $q(n_1):=\prod(1-n_1\cdot p)$ over the pins $p$ at $a$ (these
factors become pin--pin factors in $I_B$). The same holds for $\dd J$, with the same $q$, since $a\ne v$ and $q$ has no $t$. If
$q(n_1)=0$ then $J(n_1,\cdot)=\dd J(n_1,\cdot)=0$ and the term is absent. By Lemma~\ref{app:ST-B} and induction, the centred chi-square
of $J$ is
\[
 X_{I_A}+\E_{n_1}q(n_1)X_{I_B(n_1)}\le x^2S_{I_A}+x^2\,\E_{n_1}q(n_1)S_{I_B(n_1)}=2x^2S_J .
\]
ST-A (K): $X_I\le(2/3)\,x^2S_J\le(25/27)\,x^2S_I$.

In all cases $X_I\le\rho^2x^2S_I$.
\end{proof}

\begin{lemma}[ST-D, pointwise bound]\label{app:ST-D}
\textup{[hand]} Let $r\ne v$, $\theta(s):=M_I(s)^{-1}R_I(s)$ and $X_I\le x^2S_I$. Then
$\theta(s)^\dagger M_I(s)\,\theta(s)\le256\,x^2M_I(s)$ at every node with $M_I(s)\ne0$.
\end{lemma}
\begin{proof}
If $r$ has no internal site, $R_I=0$. Otherwise one term is at most the whole sum: $w_s\theta^\dagger M_I\theta\le X_I\le x^2S_I$, so
$\theta^\dagger M_I\theta\le15\,x^2S_I$. \emph{No pin at $r$:} $S_I\le(6/5)S'$ and $M_I(s)\ge(1/5)S'$ (with $S'$ the mass of the child
data, $\otimes1$ for a $Q$ stub; FC1, FC2), so the factor is at most $15\cdot6=90$. \emph{A pin $\xi$ at $r$:} $S_I\le(6/5)S'$ and
$M_I(s)=(1-s\cdot\xi)\tilde U(s)\ge(1-1/\sqrt3)(9/50)S'$ for $s\ne\xi$, so the factor is at most
$15\cdot(6/5)\cdot(50/9)/(1-1/\sqrt3)=150+50\sqrt3<256$ \textup{[exact B10]}.
\end{proof}

%----------------------------------------------------------------------
\subsection{Regions and the ratio lemma}\label{app:sec-ratio}

A \emph{region}: a finite $S$, a source $v\in S$, and a partition of the stubs into $Q$ (response), $F$ (far) and free, with
\textup{(R1)} no $F$ site at $v$ and at most one $Q$ site at $v$; \textup{(R2)} a vertex with a $Q$ site carries no other $Q$ or $F$
site. $Z_t(\tau;c):=\E$ over the internal and free spins of $p_t(v)\prod_{u\ne v}w_u$ with \textbf{all} factors kept, $\tau\in N^Q$,
$c\in N^F$; $M_t(c):=T_Q[Z_t(\cdot;c)]$, $\dd M(c):=\frac{\dd}{\dd t}M_t(c)$. Both are affine data: $M_t(c)=M_0(c)+t\,\dd M(c)$. Let
$\pi(c)$ be the product of the factors between two $F$ sites at one vertex. By Lemma~\ref{app:POS},
$M_t(c)=\pi(c)\cdot(\text{positive definite})$, so $M_t(c)=0=\dd M(c)$ if $\pi(c)=0$, and $M_t(c)>0$ otherwise.

\paragraph{Classical one-root functions.} For $q\in Q$ with vertex $u\ne v$, and the other $Q$ spins fixed at $\tau'\in N$, the map
$x\mapsto Z^0(\tau_q=x,\tau';c)$ ($Z^0$: $v$ absent) equals $\pi(c)\cdot z\cdot m^c(x)$, where $m^c$ is the normalised message
($\E m=1$) of the scalar instance on $S\setminus v$ with root $q$, the other $Q$ sites pinned at $\tau'$, $F$ pinned at $c$, everything
else free (sites towards $v$ included), pin--pin factors omitted; $z=z(\tau',c)>0$ by Lemma~\ref{app:POS}. By (R2) no factor of $\pi$
involves a $Q$ site. By (R2) the other two sites of $u$ are internal or free, so
$m^c(x)=\operatorname{tr}(K(x)R)/\operatorname{tr}((\E K)R)\ge(23/100)/(6/5)=23/120$ (FC1).

\paragraph{One-pin input.} For $q\in Q$ and $F'\subset F$, let $\Delta_q$ be a number with $|m^c(x)-m^{c'}(x)|\le\Delta_q$ for all
nodes $x$, all $\tau'$, and all $c,c'\in N^F$ that agree off $F'$. There are two sources for $\Delta_q$:
\begin{itemize}[leftmargin=2.4em]
\item[(A)] \textup{[input]} Corollary~8.6 of \cite{Uniq}: $\Delta_q=C_H\rho^{d_q}$, $C_H<22016$, $d_q$ the distance from the vertex of
 $q$ to the nearest vertex with an $F$ site. \emph{It applies as stated there:} node pins are unit vectors, and by exactness of the rule
 the node message is that paper's message at the nodes. No separate ``node form'' of the corollary is needed. (The scoping session's
 constant for a proof by node chi-squares alone is $\pi\sqrt{45}\cdot54/(1-\rho)$, about $30147$; it is not used and not checked here.)
\item[(B)] \textup{[hand]} Theorem~\ref{app:SP} below: $\Delta_q=C_1\sum_{j\in F}\rho^{\dist(q,j)}$, $C_1<31.62$, $\dist(q,j)$ the
 distance between the two vertices. No outside input.
\end{itemize}

\begin{lemma}[ST-E]\label{app:ST-E}
\textup{[hand]} Let $F'\subset F$ and $Z_t^{F'}:=\E_{c_{F'}}Z_t$. If $\pi(c)\ne0$ there are $0<a\le b$ with
$a\,Z_t^{F'}(\tau;c)\le Z_t(\tau;c)\le b\,Z_t^{F'}(\tau;c)$ for all $\tau\in N^Q$ and
\[
 \frac ba\le\kappa:=\Big(\frac{170}{23}\Big)^2\exp\!\Big(\frac{240}{23}\sum_{q\in Q,\,u_q\ne v}\Delta_q\Big).
\]
Hence $a\,M_t^{F'}(c)\le M_t(c)\le b\,M_t^{F'}(c)$, since $T_Q$ is a node sum of positive terms.
\end{lemma}
\begin{proof}
(i) $Z^1=eZ^0$, where $e$ is the mean of $w_v$ under the normalised weight of $Z^0$ ($Z^0>0$ as $\pi(c)\ne0$). We have
$23/100\le e\le17/10$: fix one site of $v$ (its $Q$ site if it has one; none is in $F$ by (R1)) at a node $s$; by
Lemma~\ref{app:separability} for $S\setminus v$ the weight in the other two is $9\operatorname{tr}((P\otimes P)R_s)$, $R_s\ge0$, and
$\E\,w(s,\cdot,\cdot)\,9\operatorname{tr}((P\otimes P)R_s)=\operatorname{tr}(K(s)R_s)$; use FC1, and sum over $s$ if $s$ is not a $Q$
site. The same holds for $e'$ of $Z^{F'}$. So
\[
 \frac{Z_t}{Z_t^{F'}}=\frac{Z^0}{Z^{0,F'}}\cdot\frac{1-t+te}{1-t+te'},
\]
with the last factor in $[23/170,\,170/23]$.

(ii) Let $\gamma(\tau):=Z^0(\tau;c)/Z^{0,F'}(\tau;c)$. Change $\tau$ to $\tilde\tau$ one $Q$ site at a time. For the site $q$ (if
$u_q=v$ nothing changes: $q$ is not a stub of $S\setminus v$), $Z^0(x,\tau';c)=\text{const}\cdot m^c(x)$, and
$Z^{0,F'}(x,\tau';c)=\E_{c'}\pi(c')z(\tau',c')m^{c'}(x)$, $c'$ running over the assignments equal to $c$ off $F'$. This is a
nonnegative combination, not identically $0$, so it is $\text{const}\cdot m^{\rm fr}(x)$ with $m^{\rm fr}$ a mixture of the $m^{c'}$.
Thus $|m^c-m^{\rm fr}|\le\Delta_q$, both are at least $23/120$, $|\log m^c(x)-\log m^{\rm fr}(x)|\le(120/23)\Delta_q$, and $\gamma$
changes by a factor at most $\exp((240/23)\Delta_q)$. Multiply over $q$ and combine with (i).
\end{proof}
\noindent \emph{Test} \textup{[FP, \texttt{NF\_test\_ratio}]}: hexagon, every value of $\tau$ and $c$, every $F'$: no violation.

%----------------------------------------------------------------------
\subsection{The single-pin bound}\label{app:sec-pin}

This section obtains the classical input from the same induction \textup{[hand]}.

\begin{definition}[Mixed-pin instance]\label{app:mixed}
Scalar (no $Q$ stub, no source $v$). $S$ is finite in a simple cubic graph; one stub is ROOT; one stub $j$ at a vertex $u$ is MIXED,
with two node values $a\ne a'$; the others are PINNED at nodes or FREE. Pins at $u$ other than $j$ are allowed. \textbf{Convention:} for
deciding which factors are omitted, the mixed stub $j$ counts as a PINNED stub, at both values: every factor between two stubs at one
vertex, each of them pinned or mixed, is omitted.
\end{definition}

So if $u$ carries an ordinary pin $p$ besides $j$, the factor $(1-a\cdot p)$ is absent from $M^a$, and $(1-a'\cdot p)$ is absent from
$M^{a'}$. Factors with the root are kept, as for any pin. $w_u|_a$ denotes the weight of $u$ with $j$ at $a$ and these factors deleted.
Thus \textbf{$M^a$ and $M^{a'}$ are exactly the root functions of the ordinary scalar instances with $j$ pinned at $a$, resp.\ $a'$}
(Section~\ref{app:sec-instances}; Definition~4.1 of \cite{Uniq}), and $m^a$, $m^{a'}$ are their normalised messages. For $0<t<1$,
$M_t:=(1-t)M^a+tM^{a'}$, $\dd M:=M^{a'}-M^a$, and $S_t$, $k$, $R=\dd M-M_tk$, $X_t:=\sum_{M_t(s)\ne0}w_sR^2/M_t$. Equivalently: the
weight at $u$ is $(1-t)\,w_u|_a+t\,w_u|_{a'}$, and $t$ occurs nowhere else.

(Why the factor must be omitted: if it were kept, $M^a\equiv0$ when $a=p$, and positive endpoint masses can have the ratio
$(24+6\sqrt3)/13>9/4$, which would break the last step of \eqref{app:eq-source}.)

By Lemma~\ref{app:POS}(c), $M^a(s)=q_r(s)\cdot(\text{positive})$. If $r\ne u$, the zeros of $M^a$ and $M^{a'}$ coincide ($s$ equal to a
pin at $r$). If $r=u$, $M^a(s)=0$ if and only if $s=a$ or $s$ is another pin at $u$. In both cases $M_t(s)=0$ forces
$M^a(s)=M^{a'}(s)=0$, so $\dd M(s)=R(s)=0$. And $S_t>0$.

\begin{theorem}[SP-C]\label{app:SP-C}
$X_t\le\tfrac94\,\rho^{2\dist(r,u)}\,S_t/(t(1-t))$ for $0<t<1$.
\end{theorem}
\begin{proof}
Induction on $|S|$, for all mixed-pin instances.

\emph{Source, $r=u$.} Put $\alpha:=\E M^a$, $\beta:=\E M^{a'}$. For numbers $A,B\ge0$ with $M=(1-t)A+tB>0$, expansion gives the
identity
\begin{equation}\label{app:eq-identity}
 \frac{(B-A)^2}{M}=\frac{A}{1-t}+\frac Bt-\frac{AB}{t(1-t)M}.
\end{equation}
Summing without the last term, and using $(\beta-\alpha)^2=S_t\big(\alpha/(1-t)+\beta/t\big)-\alpha\beta/(t(1-t))$ (which is
\eqref{app:eq-identity} for $\alpha$, $\beta$):
\begin{equation}\label{app:eq-source}
 X_t=\E\,\frac{\dd M^2}{M_t}-\frac{(\beta-\alpha)^2}{S_t}\le\frac{\alpha\beta}{t(1-t)S_t}.
\end{equation}
Since $S_t\ge\min(\alpha,\beta)$, $\alpha\beta/S_t^2\le\max(\alpha,\beta)/\min(\alpha,\beta)$. This ratio is at most $9/4$, by the
third site of $u$:
\begin{itemize}[leftmargin=1.6em]
\item \emph{internal, to a child with Husimi operator $\sigma'\ge0$ that does not depend on $a$} (no other site is mixed, and
 $S\setminus u$ does not contain $j$): $\alpha=\operatorname{tr}\big(\E_s(1-s\cdot a)K_p(s;a)\,\sigma'\big)\in
 [8/15,\,6/5]\operatorname{tr}\sigma'$ (FC3), and the same for $\beta$: ratio $\le9/4$;
\item \emph{free:} $\alpha=\beta=8/9$ \textup{[exact B11]};
\item \emph{pinned at $p$} (the factor with $j$ omitted, by the convention; $a=p$ allowed):
 $\alpha=\E_s(1-s\cdot a)(1-s\cdot p)=1+a\cdot p/3\in[2/3,\,4/3]$ \textup{[exact B11]}: ratio $\le2$.
\end{itemize}
Here $S$ may have other components; they contribute a common positive factor.

\emph{$u$ not in the component of $r$:} $\dd M=M_t\cdot\text{const}$, $X_t=0$.

\emph{Step, $\dist(r,u)=d\ge1$.} Put $x^2:=\tfrac94\,\rho^{2(d-1)}/(t(1-t))$. \textbf{Husimi form:} the root functions of the
sub-instances below have the form of Lemma~\ref{app:separability} at each $t$: at a vertex other than $u$ the weight is as before, and
at $u$, for a root $n_1$ there and third spin $y$,
\[
 f_u(n_1)=(1-t)\,c_a(y)(1-n_1\cdot a)(1-n_1\cdot y)+t\,c_{a'}(y)(1-n_1\cdot a')(1-n_1\cdot y),
\]
with $c_a(y)=1-a\cdot y$, or $1$ if $y$ is a pin (the convention), and each summand is a nonnegative multiple of
$3\operatorname{tr}(\sigma(\cdot,y)P(n_1))$ by FC4.

(a) \emph{No internal site at $r$:} $u$ is not in the component of $r$.

(b) \emph{One internal site, to a vertex $b$.} $I'$ on $S\setminus r$ with root $rb$ is a mixed-pin instance with the same $t$ (the
case $b=u$ included). Its root function $M'_t$ and $\dd M'=M'^{a'}-M'^{a}$ satisfy $M_t(s)=\E_nw(s,\cdot,n)M'_t(n)$ and
$\dd M(s)=\E_nw(s,\cdot,n)\,\dd M'(n)$. ST-A (P) or (K) with $H=\C$ gives $X_t\le(4/15)\,x^2S'\le(1/2)\,x^2S_t$ for a pin at $r$, and
$X_t\le(25/54)\,x^2S_t$ for a free site.

(c) \emph{Two internal sites, to $b_1\ne b_2$;} if one of them is $u$, call it $b_2$. Let $I_A$ have root $rb_1$ and $rb_2$ free, and
$I_B(n_1)$ have root $rb_2$ and $rb_1$ pinned at $n_1$. Both are mixed-pin instances with the same $t$ and the same mixed site. The
created pin is at $b_1\ne u$. $J_t(n_1,n_2)=q(n_1)\,M_{I_B(n_1),t}(n_2)$, with $q(n_1)$ the product over the \emph{ordinary} pins at
$b_1$, the same for $a$ and $a'$. Lemma~\ref{app:ST-B}, induction and ST-A (K): $X_t\le(1/3)\cdot2x^2S_J\le(25/27)\,x^2S_t$.
\end{proof}

\emph{Where \textup{(I1)} went.} In Theorem~\ref{app:ST-C} the source vertex must carry no pin. Here pins at $u$ are allowed; what is
used is only that no pin is ever \textbf{created} at $u$, and that factors between pins at $u$ are omitted. The source estimate
\eqref{app:eq-source} covers all third sites, and it is applied only for $0<t<1$, where its bound is finite.

\begin{theorem}[SP]\label{app:SP}
For a scalar instance with root vertex $r$ and two node pin assignments that differ only in the pin $j$ at the vertex $u$ (ordinary
instances, pin--pin factors omitted; other pins at $u$ allowed, equal to $a$ or $a'$ or not):
$|m^{a'}(s)-m^a(s)|\le C_1\,\rho^{\dist(r,u)}$ at every node $s$, with $C_1:=\tfrac32\pi\sqrt{45}<31.62$ \textup{[exact C4]}. If two
assignments differ on a set $F'$ of pins: $|m^c(s)-m^{c'}(s)|\le C_1\sum_{j\in F'}\rho^{\dist(r,u_j)}$.
\end{theorem}
\begin{proof}
$m_t:=M_t/S_t$ is smooth in $t$ on $[0,1]$, since $S_t>0$ there, and $\dd m_t/\dd t=R/S_t$. One term of the sum:
$w_sR(s)^2\le X_tM_t(s)$. So
\[
 \Big|\frac{\dd m_t}{\dd t}\Big|\le\Big(\frac{X_t\,m_t(s)}{w_sS_t}\Big)^{1/2}\le\frac32\,\rho^d\,(15\cdot3)^{1/2}\,(t(1-t))^{-1/2},
\]
using $m_t\le3$: $m_t(s)=3\operatorname{tr}(\sigma P(s))$ with $\sigma\ge0$, $\operatorname{tr}\sigma=1$
(Lemma~\ref{app:separability}). Now $\int_0^1(t(1-t))^{-1/2}\dd t=\pi$. Change the pins of $F'$ one at a time (each step is an instance
with node pins).
\end{proof}
\noindent Applied to $S\setminus v$, root $q$ and $F'\subset F$, this gives (B) of Section~\ref{app:sec-ratio}. (Distances in
$S\setminus v$ are at least those in $G$.)

\emph{Test of the steps in place} \textup{[FP, \texttt{NF\_test\_steps}]}: on graphs with loops, for the restored-vertex source and for
the mixed pin, $720$ single steps with $S\setminus r$ built independently: the recursion, $J=qM_{I_B}$, the chain rule and each step
inequality hold (identities to $10^{-13}$ or better).

\paragraph{What this does not give.} The sum over pins must converge. In this paper it is used for cell rectangles (the sum
$\Sigma_{QF}$ of Section~\ref{sec:region}), where it does; in the source write-up it is used for brick-wall windows. On graphs with exponential growth (about $2^k$ pins at distance $k$, $2\rho>1$) it diverges. It is no substitute for
Corollary~8.6 in the uniqueness proof of \cite{Uniq}.

\emph{Test} \textup{[FP, \texttt{NF\_test\_region} T5]}: ten small graphs, up to three pins, every pin value, $t$ from $0.001$ to
$0.999$: no violation; the largest ratios to the bounds are in the output file.

%----------------------------------------------------------------------
\subsection{The flow bound for all node pinnings}\label{app:sec-flowbound}

Let a region satisfy (R1), (R2). Put $S_t:=\E_cM_t(c)=S_0+t\Delta$ ($\Delta:=\E_c\,\dd M(c)$), $k_t:=S_t^{-1}\Delta$, and
$K(t):=k_t^\dagger=\Delta S_t^{-1}$ on $H_Q$.

\begin{theorem}[ST-F]\label{app:ST-F}
\textup{[hand]} \textbf{For every $c\in N^F$ and $t\in[0,1]$:}
\[
 -\delta M_t(c)\le\dd M(c)-\tfrac12\big(K(t)M_t(c)+M_t(c)K(t)^\dagger\big)\le\delta M_t(c),\qquad
 \delta:=64\sqrt\kappa\sum_{j\in F}\rho^{\dist(u_j,v)},
\]
with $\kappa$ from Lemma~\ref{app:ST-E}.
\end{theorem}
\noindent The same holds for quantised far sites: multiply by $\bigotimes_j3P(c_j)\ge0$ and apply $\E_c$ (this is the true boundary
state, by exactness).
\begin{proof}
If $M_t(c)=0$ all terms vanish. Otherwise put $g:=M_t(c)^{-1}\dd M(c)$. Then
$\dd M-\tfrac12(KM+MK^\dagger)=\operatorname{Herm}(M(g-k_t))$, so $\nrm{M^{1/2}(g-k_t)M^{-1/2}}\le\delta$ suffices. Order $F$ as
$1,\dots,l$. By \eqref{app:eq-telescope}, $g-k_t=\sum_j\theta_j$; $\theta_j$ is $M_{I_j}^{-1}R_{I_j}$ at root value $c_j$ for the
operator instance $I_j$: $S$, $v$, $t$, $Q$ as given, root $j$, sites $1,\dots,j-1$ pinned at $c_1,\dots,c_{j-1}$, sites
$j+1,\dots,l$ free. ((I1), (I2) follow from (R1). $M_j(c_1,\dots,c_j)$ is $M_{I_j}(c_j)$ times the omitted factors between earlier
pins, which are nonzero and have no $t$.) The root vertex $u_j\ne v$ by (R1). By Theorem~\ref{app:ST-C} and Lemma~\ref{app:ST-D},
$\theta_j^\dagger M_j\theta_j\le256\cdot16\,\rho^{2d_j}M_j=(64\rho^{d_j})^2M_j$, where $d_j=\dist(u_j,v)$. By Lemma~\ref{app:ST-E} with
$F'=\{j+1,\dots,l\}$, $aM_j\le M_t(c)\le bM_j$, $b/a\le\kappa$, so
$\theta_j^\dagger M_t(c)\,\theta_j\le b\,(64\rho^{d_j})^2M_j\le\kappa\,(64\rho^{d_j})^2M_t(c)$. Sum over $j$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:flow}]
This is Theorem~\ref{app:ST-F}, with the numbers $\Delta_q$ in $\kappa$ taken from source (B) of Section~\ref{app:sec-ratio}
(Theorem~\ref{app:SP}).
\end{proof}

%----------------------------------------------------------------------
\subsection{Integration of the flow in closed form}\label{app:integration}

\textup{[hand]} Put $C:=S_0^{1/2}$ and $X:=C^{-1}\Delta C^{-1}$. Then $S_t=C(1+tX)C>0$ on $[0,1]$, so $1+tX>0$. Put
$V(t):=C(1+tX)^{-1/2}C^{-1}$. Since $K(t)=\Delta S_t^{-1}=CX(1+tX)^{-1}C^{-1}$,
$V'=-\tfrac12CX(1+tX)^{-3/2}C^{-1}=-\tfrac12V\,K(t)$, and $V(0)=1$. For fixed $c$ let
$f(t):=\langle\chi,VM_t(c)V^\dagger\chi\rangle\ge0$. Then
$f'=\langle V^\dagger\chi,(\dd M-\tfrac12(KM+MK^\dagger))V^\dagger\chi\rangle$, so $|f'|\le\delta f$ by Theorem~\ref{app:ST-F}; hence
$e^{-\delta}f(0)\le f(1)\le e^{\delta}f(0)$ ($e^{\delta t}f$ is nondecreasing and $e^{-\delta t}f$ nonincreasing). With
$\boldsymbol{Y:=V(1)^{-1}=C(1+X)^{1/2}C^{-1}}$, invertible and \textbf{independent of $c$}:
\[
 e^{-\delta}\,YM_0(c)Y^\dagger\le M_1(c)\le e^{\delta}\,YM_0(c)Y^\dagger\qquad\text{for all}\ c\in N^F.
\]
(Also $YS_0Y^\dagger=S_1$.) No ODE theorem is needed.

%----------------------------------------------------------------------
\subsection{Constants}\label{app:sec-constants}

The first column of numbers is that of the earlier write-up with sphere certificates, the second that of the present proof. The rows
of the write-up's table that concern its theorem on brick-wall windows are left out with that part; the constants for cell rectangles
are in Section~\ref{sec:constants}.

\begin{center}
\begin{tabular}{lll}
\toprule
 & earlier write-up & here \\
\midrule
FC-K, FC-P, FC-Q & $1/3$, $4/15$, $4/15$ & the same at the nodes ($40/81$ is enough for P, Q) \\
source & $16$ & $16$ \\
ST-D & $47^2=2209$ & $256$ \\
prefactor in ST-F & $188$ & $64$ \\
source factor in ST-E & $(800/23)^2$ & $(170/23)^2$ \\
\bottomrule
\end{tabular}
\end{center}

The bounds stay astronomically large and explain no measured number.

\begin{remark}[What is proved for which pins]\label{app:pins}
All statements of this appendix are for \textbf{node} pinnings of the far sites, hence for quantised far sites and wider regions. The
earlier write-up claims more (all unit vectors), by the sphere certificates (Remark~\ref{rem:sphere}). The present proof does not give
that: the chain rule sums each far spin over nodes, and a value off the nodes is not a term of that sum.
\end{remark}

%======================================================================
\section*{Statements and declarations}

\paragraph{Funding.} No funding was received for this work.

\paragraph{Conflict of interest.} The author is the founder and sole member of Other Mindset Lab LLC, which operates the websites
othermindset.com and othermindsetlab.com, including the public workspace (the Long Table) on which this work was carried out and
recorded. The author declares no other financial or non-financial interests.

\paragraph{Preprint and licence.} This is a preprint, dated 25 December 2026, deposited on Zenodo with DOI 10.5281/zenodo.25628700. It is
distributed under the Creative Commons Attribution 4.0 International licence (CC BY 4.0). It is not refereed.


\begin{thebibliography}{99}
\bibitem{AKLT87} I. Affleck, T. Kennedy, E. H. Lieb, H. Tasaki, Rigorous results on valence-bond ground states in antiferromagnets,
\emph{Phys. Rev. Lett.} 59 (1987) 799--802. doi:10.1103/PhysRevLett.59.799.
\bibitem{AKLT88} I. Affleck, T. Kennedy, E. H. Lieb, H. Tasaki, Valence bond ground states in isotropic quantum antiferromagnets,
\emph{Comm. Math. Phys.} 115 (1988) 477--528. doi:10.1007/BF01218021.
\bibitem{Anon26} Anonymous, A deterministic spectral-gap certificate for the spin-2 AKLT model on the kagome lattice, version
0.3.1-candidate, 30 September 2026, Zenodo, doi:10.5281/zenodo.23070704 (computer-assisted; not refereed).
\bibitem{AL26} P. M. Aronow, P. Lopatto, Uniform spectral gap for the AKLT model on the square lattice, preprint, Hexagon 2611.00580v1
(November 2026), \url{https://hexagonmath.org/pdf/2611.00580} (not refereed; machine-written by its authors' note).
\bibitem{Ch26} S. Cheng, Bath-induced locality in random projected entangled pair states: classical simulability, sampling, and the
sign problem, arXiv:2612.16862v2 (2026).
\bibitem{Class} A. R. Cohen, A uniform spin-2 AKLT gap on line graphs of bipartite cubic graphs of girth at least six: kagome,
hyperkagome and other three-dimensional lattices, version 1, 3 December 2026, Zenodo, doi:10.5281/zenodo.24744976 (computer-assisted;
not refereed).
\bibitem{Uniq} A. R. Cohen, Uniqueness of the frustration-free state of the spin-2 AKLT model on line graphs of cubic graphs,
17 December 2026, Zenodo, doi:10.5281/zenodo.25335569 (not refereed).
\bibitem{De26} D. Demin, The sharp universal degree threshold for the undecorated AKLT gap, version 1.0, 23 December 2026, Zenodo,
doi:10.5281/zenodo.25552443 (not refereed).
\bibitem{GPW21} W. Guo, N. Pomata, T.-C. Wei, Nonzero spectral gap in several uniformly spin-2 and hybrid spin-1 and spin-2 AKLT models,
\emph{Phys. Rev. Research} 3 (2021) 013255. doi:10.1103/PhysRevResearch.3.013255.
\bibitem{JNY26} T. Jackson, B. Nachtergaele, A. Young, Local topological quantum order and spectral gap stability for the AKLT models on the
hexagonal and Lieb lattices, \emph{Comm. Math. Phys.} 407 (2026) 261. doi:10.1007/s00220-026-05752-9; arXiv:2605.12184v3.
\bibitem{Kast26} M. J. Kastoryano, Spectral gap of the hexagonal AKLT model via boundary-state factorization, arXiv:2609.27993 (2026).
\bibitem{KL18} M. J. Kastoryano, A. Lucia, Divide and conquer method for proving gaps of frustration free Hamiltonians,
\emph{J. Stat. Mech.} (2018) 033105. doi:10.1088/1742-5468/aaa793; arXiv:1705.09491.
\bibitem{KLP19} M. J. Kastoryano, A. Lucia, D. P\'erez-Garc\'{\i}a, Locality at the boundary implies gap in the bulk for 2D PEPS,
\emph{Comm. Math. Phys.} 366 (2019) 895--926. doi:10.1007/s00220-019-03404-9.
\bibitem{KLT88} T. Kennedy, E. H. Lieb, H. Tasaki, A two-dimensional isotropic quantum antiferromagnet with unique disordered ground state,
\emph{J. Stat. Phys.} 53 (1988) 383--415. doi:10.1007/BF01011563.
\bibitem{LSW20} M. Lemm, A. W. Sandvik, L. Wang, Existence of a spectral gap in the Affleck--Kennedy--Lieb--Tasaki model on the hexagonal
lattice, \emph{Phys. Rev. Lett.} 124 (2020) 177204. doi:10.1103/PhysRevLett.124.177204.
\bibitem{MKL20} J. Martyn, K. Kato, A. Lucia, Deformations of the boundary theory of the square-lattice AKLT model,
\emph{Phys. Rev. B} 102 (2020) 035121. doi:10.1103/PhysRevB.102.035121.
\bibitem{MZMAG26} S. Midha, Y. F. Zhang, D. Malz, D. A. Abanin, S. Gopalakrishnan, Algorithmic locality of quantum tensor network belief
propagation, arXiv:2604.21919 (2026).
\bibitem{NSY22} B. Nachtergaele, R. Sims, A. Young, Quasi-locality bounds for quantum lattice systems. Part II. Perturbations of
frustration-free spin models with gapped ground states, \emph{Ann. Henri Poincar\'e} 23 (2022) 393--511. doi:10.1007/s00023-021-01086-5.
\bibitem{NSY24} B. Nachtergaele, R. Sims, A. Young, Stability of the bulk gap for frustration-free topologically ordered quantum lattice
systems, \emph{Lett. Math. Phys.} 114 (2024) 24. doi:10.1007/s11005-023-01767-8; arXiv:2102.07209.
\bibitem{PW20} N. Pomata, T.-C. Wei, Demonstrating the Affleck--Kennedy--Lieb--Tasaki spectral gap on 2D degree-3 lattices,
\emph{Phys. Rev. Lett.} 124 (2020) 177203. doi:10.1103/PhysRevLett.124.177203.
\bibitem{Zh26} R. Zhong, Uniform spectral gap and stability for the spin-2 square-lattice AKLT model with free boundaries, preprint,
Hexagon 2611.00644v2 (November 2026), \url{https://hexagonmath.org/pdf/2611.00644} (not refereed; conditional on an estimate of
\cite{AL26}).
\end{thebibliography}
\end{document}